\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Improved bounds for powers of two with few odd decimal digits},
  pdfauthor={Bogdan Dumitru}
}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{inputclaim}[theorem]{Proposition}
\newtheorem{numclaim}[theorem]{Numerical estimate}

\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\EE}{\mathbb E}

\newcommand{\T}{\mathcal T}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cl}{\mathcal C}
\newcommand{\units}[1]{(\Z/5^{#1}\Z)^\times}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\ord}{ord}
\title{Improved bounds for powers of two with few odd decimal digits}
\author{Bogdan Dumitru}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $S_K(X)$ count the positive exponents $n\le X$ for which $2^n$
has at most $K$ odd decimal digits. We prove $S_K(X)\ll_K X^{0.504513}$
by a computer-assisted argument. For all but $o(X)$ positive steps $a\le X$
coprime to five, at most $O_K(X^{0.492762})$ positive exponents
$b+aj$, $1\le j\le X$, satisfy the same condition, uniformly in $b$. The exceptional set may
contain $1$. Both bounds come from splitting a decimal suffix into
two blocks. For a fixed step we group the lower blocks that produce
the same Fourier frequency before applying Parseval.
\end{abstract}

\section{Introduction}

The known powers of two with only even decimal digits are
$2,4,8,64,2048$ \cite{oeis}. Finiteness remains open.
We improve the exponent $0.55635$ of \cite{v2}.

\begin{theorem}\label{thm:fixedK}
For every fixed integer $K\ge0$ and all $X\ge2$,
\[
 S_K(X):=\#\{1\le n\le X:2^n\text{ has at most }K
                  \text{ odd decimal digits}\}\ll_K X^{0.504513}.
\]
\end{theorem}

The key to prescribing odd digits is a carry. When doubling
$x=\sum x_i10^i$, an incoming carry cannot change whether $2x_i$
reaches ten. Thus the digit in position $i+1$ of $2x$ is odd exactly
when $x_i\ge5$, including a possible leading one. For instance,
$4096$ doubles to $8192$, and subtracting $55$ from $4096$ leaves
$4041$, a word on $\{0,1,2,3,4\}$. Each parity pattern similarly
specifies a translate of the set of words on this alphabet.

Fix $p>1$ and for large $X$ put
\begin{equation}\label{eq:scales}
 L=\floor{\frac{\log_5 X}{2p-1}},\qquad t=\floor{pL},\qquad H=5^L .
\end{equation}
For $a,m\ge1$ integral, let $N_{a,m,\eps}(X)$ be the supremum over
$b\in\Z$ of the number of $1\le j\le X$ with $b+aj\ge1$ for which
the last $2t+1$ digits of $m2^{b+aj}$ have prescribed parities
$\eps_0,\ldots,\eps_{2t}$, starting at the units and padding with zeros.
Write $N_a(X)$ for the analogous count with $m=1$ and \emph{all}
digits even. Thus $S_0(X)\le N_1(X)$ and $N_a(X)\le N_{a,1,\boldsymbol0}(X)$.

\begin{theorem}[most steps]\label{thm:most}
Take $p=3.3126$. For each pattern $\eps$, outside a proportion
$O(0.99993^L)$ of the classes in $\units{t}$,
$N_{a,m,\eps}(X)\ll X^{0.492762}$ simultaneously for all positive
representatives $a$ and all $m$ coprime to five. The constants are absolute.
\end{theorem}

\begin{proposition}[individual steps]\label{prop:individual}
Take $p=3.82255$. Uniformly for $5\nmid a$,
$N_a(X)\ll X^{0.504513}$.
\end{proposition}

Corollary~\ref{cor:patterns} gives the individual estimate
for every pattern and every $m$ coprime to five. In both results the strict gap before rounding
absorbs the $O_K(L^K)$ patterns with at most $K$ odd digits.
Since $5^t=o(X)$, Theorem~\ref{thm:most} then gives the assertion
in the abstract, although $a=1$ may always be exceptional.

\paragraph{Plan.}
The lower block $W$ selects frequencies proportional to $h/(aW)$
in the upper block. Averaging over $a$ gives a moment bound
(Section~\ref{sec:average}). For fixed $a$, completing the short
$h$-sum introduces a quadratic phase. Section~\ref{sec:slopes}
reduces the problem to a moment estimate for linear sums and a
bound for the shared frequencies in that phase.
Sections~\ref{sec:moments} and~\ref{sec:projection} prove these
estimates using the numerical bounds of Appendices~\ref{sec:cert}--\ref{app:corr}.
Appendix~\ref{app:lean} specifies what is proved in Lean.

\section{A suffix and its Fourier transform}\label{sec:suffix}

Write $e(x)=\exp(2\pi i x)$ and let
\[
 \D_s=\left\{\sum_{i=0}^{s-1}d_i10^i:0\le d_i\le4,\ d_i\in\Z\right\},
 \quad D_s(c)=\{V\in\D_s:V\equiv c\pmod{2^s}\}.
\]
We call the binary class $c$ a carry. Appendix~\ref{sec:cert} proves
\begin{equation}\label{eq:carry}
 \max_c |D_s(c)|\ll r^s,\qquad r=2.500001.
\end{equation}
In modular quotients we invert the denominator in the indicated modulus.
\begin{lemma}\label{lem:pattern}
Suppose $\eps_0=0$ and put $J=\sum_{i=1}^{2t}5\eps_i10^{i-1}$.
For $n\ge1$ the last $2t+1$ decimal digits of $m2^n$ have pattern
$\eps$ if and only if
\[
            m2^{n-1}\bmod 10^{2t}\ \in\ J+\D_{2t}.
\]
If $\eps_0=1$, no such $n$ exists.
\end{lemma}
\begin{proof}
By the carry rule, digit $i$ of $m2^{n-1}$ belongs to
$5\eps_{i+1}+\{0,\ldots,4\}$ for $0\le i<2t$ precisely when the
higher parities agree. Adding $J$ causes no carry. The units digit
of $m2^n$ is even.
\end{proof}

Since $\ord_5(2)=4$ and $v_5(2^{4\cdot5^i}-1)=i+1$ by binomial
expansion from $16=1+3\cdot5$, the powers of two exhaust the units
modulo $5^s$ with period $P_s=4\cdot5^{s-1}$. On the cycle of
length $P=P_{2t}$ put
\[
 f_J(j)=\ind_{\{2^{2t+j}\bmod10^{2t}\ \in\ J+\D_{2t}\}},
 \qquad
 \widehat f_J(h)=\sum_{j=0}^{P-1} f_J(j)e(hj/P),
\]
with $0\le j<P$. For $n>2t$ choose $2^\lambda\equiv m\bmod5^{2t}$.
Since $2^{2t}\mid m2^{n-1}$, the Chinese remainder theorem identifies
the indicator in Lemma~\ref{lem:pattern} with $f_J(n-1-2t+\lambda)$.

\paragraph{The reciprocal frequency.}
For real $x$ and integral $\xi$ put
\[
 R_s(c,x;\xi)=\sum_{V\in D_s(c)}e\big((x+\xi)V/10^s\big).
\]
Shifting $\xi$ by $5^s$ multiplies every term by the same phase.
Write $J=J_0+10^tJ_1$ with $0\le J_0,J_1<10^t$ and put
\[
 \U_t(J_0)=\{W\in J_0+\D_t:2^t\mid W,\ 5\nmid W\},\qquad
 c(W)\equiv-5^{-t}(W/2^t)\pmod{2^t}.
\]
Then $\Delta_t=(2^{P_t}-1)/5^t$ is a unit modulo five.
Set $C_t\equiv2^{2t}\Delta_t^{-1}\pmod{5^t}$.
\begin{lemma}\label{lem:fourier}
We have $\widehat f_J(0)\ll r^{2t}$ and, for every integer $h$,
\begin{equation}\label{eq:reciprocal}
 |\widehat f_J(h)|\le
 \sum_{W\in\U_t(J_0)}
 \abs{R_t\big(c(W)-J_1,0;C_t h/W\big)} .
\end{equation}
\end{lemma}
\begin{proof}
One period runs once through the multiples of $2^{2t}$ coprime
to five modulo $10^{2t}$, giving $\widehat f_J(0)\le |D_{2t}(-J)|$.
Write $j=j_0+P_ty$, $0\le j_0<P_t$, $0\le y<5^t$. Each admissible
lower word $W=2^{2t+j_0}\bmod10^t$ occurs for just one $j_0$.
In the full residue $W+10^t V(y)$, divisibility by $2^{2t}$ forces
$V(y)=c(W)+2^tu(y)$. Expanding and dividing the difference at $y$ and $0$ by $10^t2^t$ gives
\[
 2^{2t+j_0+P_ty}\equiv2^{2t+j_0}(1+5^t\Delta_ty)\pmod{10^{2t}},
 \qquad u(y)-u(0)\equiv2^{j_0}\Delta_ty\pmod{5^t}.
\]
As $W\equiv2^{2t+j_0}\bmod5^t$, the bijection $y\mapsto u$ has
inverse slope $C_t/W$. Thus $e(hy/5^t)$ equals a constant phase times
$e((C_t h/W)(V-J_1)/10^t)$. Sum over $V-J_1\in D_t(c(W)-J_1)$
and take absolute values over $W$.
\end{proof}

\paragraph{Uniformity in the starting point.}

For $C\in\units{t}$ define
\[
 \T_J(C)=\frac1H\sum_{h=1}^{H-1}
 \sum_{W\in\U_t(J_0)}
 \abs{R_t\big(c(W)-J_1,0;Ch/W\big)} .
\]

\begin{proposition}\label{prop:transfer}
For fixed $p>1$, with the scales in \eqref{eq:scales} and $5\nmid am$,
\begin{equation}\label{eq:transfer}
 N_{a,m,\eps}(X)\ll_p t+\frac{r^{2t}}H+\T_J(C_t/a)
 \qquad(\eps_0=0).
\end{equation}
In particular, if $\T_J(C_t/a)\ll r^{2t}/H$, the exponent of $X$ is
\begin{equation}\label{eq:exponent}
             E(p)=\frac{2p\log r-\log 5}{(2p-1)\log 5}.
\end{equation}
\end{proposition}
\begin{proof}
Discard at most $2t$ exponents in $[1,2t]$. We sum $f_J(aj+b')$
on an interval of at most $X$ indices. For odd $a$ the map
$j\mapsto aj+b'$ permutes the cycle, so the Fourier moduli are
$|\widehat f_J(ha^{-1})|$ with inversion modulo $P$. The Fej\'er kernel
\[
 \mathcal K_H(x)=H^{-1}\abs{\sum_{v=0}^{H-1}e(vx)}^2
       =\sum_{|h|<H}(1-|h|/H)e(hx)
\]
is at least $4H/\pi^2$ for $|x|\le1/(2H)$ by the sine quotient.
Since $X/P\asymp_p H^{-1}$, $O_p(1)$ translates of
$\pi^2\mathcal K_H/(4H)$ majorize the interval on the circle of $j/P$.
Sum over the cycle, pair opposite frequencies and apply
\eqref{eq:reciprocal}, which uses $a^{-1}$ only modulo $5^t$.

For even $a$ choose odd $a'\equiv a\bmod5^{2t-1}$. On $j\equiv v\bmod4$,
$aj\equiv a'j+(a-a')v\bmod P$. Extend each of the four nonnegative
sums to the full interval and apply the odd case with the same $C_t/a$.
Finally $r^{2t}/H\asymp_p X^{E(p)}$ with $E(p)>0$.
\end{proof}

\section{Averaging over the step}\label{sec:average}

We use uniform probability on finite residue spaces unless indicated.
The map $a\mapsto C_t/a$ permutes the units modulo $5^t$.

\begin{theorem}[digit transform at a fixed carry]\label{thm:transform}
Put $q=80/59$ and $\rho=1.5379$. Then
\begin{equation}\label{eq:transform}
 \sup_{c\in\Z,\ x\in\R}
 \left(5^{-s}\sum_{\xi\bmod5^s}|R_s(c,x;\xi)|^q\right)^{1/q}
 \ll \rho^s .
\end{equation}
\end{theorem}

\paragraph{From a moment to a count.}
Suppose \eqref{eq:transform} holds with some $\rho$ and take
$\sigma>r\rho$. For fixed $W,h$ and uniform $C\in\units{t}$, $Ch/W$
is uniform among residues of valuation $v=v_5(h)$, a fraction
$4\cdot5^{-v-1}$ of all residues. Restricting the moment costs
$O(5^{v/q})$ in norm. There are at most $H/5^v$ such $h$ and
$|\U_t(J_0)|\le |D_t(-J_0)|\ll r^t$. Thus Minkowski gives
\begin{equation}\label{eq:moment}
 \norm{\T_J}_q\ll(r\rho)^t\sum_{0\le v<L}5^{-v(1-1/q)}\ll\sigma^t .
\end{equation}
By Markov, $\T_J(C)>r^{2t}/H$ on a proportion $O(\omega^L)$, with
$\omega=[5(\sigma/r^2)^p]^q$. Elsewhere \eqref{eq:transfer} gives
$O(X^{E(p)})$, independently of $b,m$. The last two columns give upper bounds.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Input & $\rho$ & $\sigma$ & $p$ & $\omega$ & $E(p)$\\
\midrule
Theorem~\ref{thm:transform} & 1.5379 & 3.84476 & 3.3126 & .999921 & .492761736\\
Parseval & 1.58114 & 3.952852 & 3.51295 & .999998 & .4978529\\
\bottomrule
\end{tabular}
\end{center}
The first row proves Theorem~\ref{thm:most} subject to \eqref{eq:transform}.
For either row, summing over the patterns with at most $K$ odd digits costs
$O_K(L^K)$ in both the count and the exceptional proportion.
The latter still tends to zero, and each class has at most
$X/5^t+1$ representatives up to $X$. This proves the claimed
fixed-$K$ extension with the rounded exponent.

\subsection{Interpolation of digit polynomials}
Center each digit by subtracting two. For $|z|\le1$ let
\[
 g_z(y)=\sum_{d=-4}^{4} u_{|d|}(z)e(dy),\qquad
 (u_0,u_1,u_2,u_3,u_4)=(1,1-A,1-B,B,A),
\]
where $A(z)=10^{-5}\sum_{j=1}^8 A_j z^j$ and
$B(z)=10^{-5}\sum_{j=1}^8 B_j z^j$ have the following coefficients.
\begin{center}
\small
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
$j$ & 1&2&3&4&5&6&7&8\\
\midrule
$A_j$&6994&$-240$&$-2587$&22&1733&$-44$&$-1344$&376\\
$B_j$&24970&$-6588$&$-7310$&3780&4206&$-2786$&$-2810$&2750\\
\bottomrule
\end{tabular}
\end{center}
In each class modulo five the coefficients sum to one, so
$g_z(0)=5$ and $g_z(j/5)=0$ for $5\nmid j$. Retain in
$\prod_{i<s} g_z(10^i y)$ the frequencies congruent to
$c'=c-2(10^s-1)/9\bmod2^s$ and evaluate at $y=(x+\xi)/10^s$
for $0\le\xi<5^s$. The resulting analytic vector $V(z)$ satisfies
$|V_\xi(0)|=|R_s(c,x;\xi)|$.

\begin{lemma}\label{lem:disc}
On $-\pi\le\theta\le\pi$ let $p_\theta=1$ for
$|\theta|\le19\pi/40$ and $p_\theta=2$ elsewhere. Then
\[
 \log\norm{V(0)}_q\le\frac{1}{2\pi}\int_{-\pi}^{\pi}
        \log\norm{V(e^{i\theta})}_{p_\theta}\,d\theta.
\]
\end{lemma}
\begin{proof}
For $V(0)\ne0$ put $b_\xi=|V_\xi(0)|/\norm{V(0)}_q$.
Take analytic $h$ with real part the Poisson extension of
$q(1-1/p_\theta)$ and $h(0)=q-1$, possible since
$1/q=19/40+(21/40)/2$. The analytic function
\[
 5^{-s}\sum_{b_\xi>0}V_\xi(z)b_\xi^{h(z)}
                       \overline{V_\xi(0)}/|V_\xi(0)|
\]
equals $\norm{V(0)}_q$ at zero. The multipliers have modulus one
on the first arc and normalized $L^2$ norm one on the second.
Apply H\"older and the logarithmic mean inequality on circles tending
to the boundary. Reverse Fatou applies since $\Re h$ is bounded,
and the two endpoints have measure zero.
\end{proof}

\paragraph{Boundary estimates.}
On the first arc the filter modulo $2^s$ and the $5^s$ samples
together run through all $10^s$ grid points. Hence
\begin{align}
 \norm{V(z)}_1
 &\le 10^{-s}\sum_{a=0}^{10^s-1}
       \prod_{i=0}^{s-1}\abs{g_z(10^i(a+x)/10^s)}
   =(\mathcal L_z^s 1)(\{x\}),\label{eq:firstarc}\\
 (\mathcal L_z f)(x)
 &=\frac1{10}\sum_{j=0}^9 |g_z((j+x)/10)|f((j+x)/10).\notag
\end{align}
Here $\{x\}$ is the fractional part of $x$. If $1/20\le f\le5$
and $\mathcal L_z f\le\beta f$ on $[0,1]$, positivity gives
$\norm{V(z)}_1\le100\beta^s$.

On the second arc, digits in $[-4,4]$ give distinct frequencies
by successive reduction modulo ten. Their range has length
$8(10^s-1)/9<10^s$. Retained frequencies agree modulo $2^s$, so
orthogonality on the $5^s$ samples kills all cross terms. Thus
$\norm{V(z)}_2^2$ is the product mass in class $c'$ for digit weights
$w_d=|u_{|d|}(z)|^2$. Put
\[
 G_z(y)=\sum_{d=-4}^4 w_d e(dy),\quad W=G_z(0),\qquad
 E_k(z)=\sum_{\substack{0\le a<2^k\\a\ {\rm odd}}}
            \prod_{i=0}^{k-1}\frac{|G_z(10^ia/2^k)|}{W}.
\]
Apply the binary character bound \eqref{eq:renewgeneral} of
Appendix~\ref{app:renew} with $m=d=1$, $\eta_k=E_k(z)$. For fixed $k$
we obtain $\norm{V(z)}_2\ll_k\beta^s$ whenever
\begin{equation}\label{eq:secondarc}
                    \beta^2\ge W(1+E_k(z))/2 .
\end{equation}

Appendix~\ref{sec:cert} supplies piecewise constant rates for
\eqref{eq:firstarc} and \eqref{eq:secondarc}, with $k=20$ on the
second arc. By conjugation and digit symmetry they are even. Their
geometric mean on $[0,\pi]$ is at most $1.537879$, so
Lemma~\ref{lem:disc} proves \eqref{eq:transform} uniformly in $c,x,s$.

\subsection{The second moment alone}
\begin{corollary}\label{cor:secondmoment}
For each fixed $K\ge0$, for all but $o(X)$ positive steps $a\le X$
coprime to five, at most $O_K(X^{0.497853})$ indices $1\le j\le X$
have $b+aj\ge1$ and $m2^{b+aj}$ with at most $K$ odd decimal
digits. The bound holds simultaneously for all $b\in\Z$ and all
positive $m$ coprime to five.
\end{corollary}

\begin{proof}
For $V,W\in D_s(c)$ the difference is divisible by $2^s$, so
averaging $e(\xi(V-W)/10^s)$ over $\xi\bmod5^s$ forces $V=W$.
Thus $\norm{R_s(c,x;\cdot)}_q\le\norm{R_s(c,x;\cdot)}_2
=|D_s(c)|^{1/2}\ll r^{s/2}$. Since $\sqrt r<1.58114$, the
Parseval row at $p=3.51295$ gives the result.
\end{proof}

Lean uses the carry estimate of \cite{v2} for $r>5/2$ and rational
logarithm bounds. Restricting the transfer to frequencies divisible
by four replaces $C_t/a$ by $4C_t/a$, still a permutation of the
units, and requires inversion only modulo $5^{2t-1}$.

\section{Individual steps and the choice of block lengths}\label{sec:slopes}

For a fixed step we must bound $\T_J(C)$ at a single unit $C$.
We keep the lower translation $\tau=J_0$ fixed at every length.
Write
\[
 U_s=\{\tau+V:V\in D_s(-\tau),\ 5\nmid\tau+V\}.
\]
Thus $U_t=\U_t(J_0)$. Even at shorter lengths we keep the actual
integers $\tau+V$. Every extension of $P\in U_i$ then has the
form $P+10^iV$ with $V$ in one binary class. Indeed $2^{i+j}\mid P+10^iV$
fixes $V\equiv-5^{-i}(P/2^i)\bmod 2^j$. To remove
the upper carry, including $J_1$, put
\[
 F_s(y)=\prod_{j=0}^{s-1}\sum_{d=0}^4 e(d10^j y),\qquad
 \Phi_s(x)=2^{-s}\sum_{v=0}^{2^s-1}
     \abs{F_s\left(\frac{x+5^s v}{10^s}\right)} .
\]
The binary character filter yields $|R_s(c,x;\xi)|\le\Phi_s(x+\xi)$.
The function $\Phi_s$ is even and $5^s$-periodic. We set $\Phi_0=1$.

\paragraph{Splitting a word.}
For $0\le a_0<5^i$, integral $a_0,w$ and $0\le x_0<1$, put
$y_v=(a_0+x_0+5^iv)/10^i$. Then
\begin{equation}\label{eq:split}
 \Phi_{i+j}(a_0+x_0+5^i w)
 =2^{-i}\sum_{v=0}^{2^i-1}|F_i(y_v)|
       \Phi_j\big(y_v+2^{-i}(w-v)\big).
\end{equation}
Here $2^{-i}$ inside $\Phi_j$ is taken modulo $5^j$. Indeed, group
the averaging index $u$ by $w+5^ju=v+2^iz$. For fixed $v$ the
$z$ run through the lifts of $2^{-i}(w-v)\bmod5^j$ modulo $10^j$.
The last $i$ factors give $|F_i(y_v)|$ and the others give $\Phi_j$.
The outer weights sum to $\Phi_i(a_0+x_0)$. In particular
$\sup\Phi_s\le3^s$ since $\Phi_1(x)=\max(|4z^2-1|,2|z|)$ with
$z=\cos(2\pi x/10)$.

For a unit slope $\theta$ modulo $5^s$ define
\[
 A_s(\theta;x)=\sum_{W\in U_s}\Phi_s(x-\theta W),\qquad
 B_s(\theta)=\sup_{c,y}\sum_{V\in D_s(c)}\Phi_s(y+\theta V).
\]
Set $B_0=1$. In $A_s$ the shift and translation are fixed before
taking the norm. In $B_s$ both the carry $c$ and the real shift $y$
can depend on the slope.

\begin{inputclaim}[moments of the slopes]\label{inp:slope}
Let $a_*=3.95541$, $D=4.17643$, $b_g=4.6696$. There is a partition of
the unit residues modulo $5^8$ into five classes $\cl$, with the
parameters in Table~\ref{tab:slope}, such that for $s\ge8$
\begin{equation}\label{eq:slopemoments}
 \sup_{x\in\R}\norm{\ind_\cl A_s(\cdot;x)}_u\ll a_*^s,\qquad
 \norm{\ind_\cl B_s}_v\ll D^s,\qquad
 \norm{\ind_\cl B_s}_\infty\ll b^s .
\end{equation}
The bounds are uniform in $\tau$. The indicator selects $\cl$ by
reduction modulo $5^8$ under uniform measure on all units.
In particular $B_s\ll b_g^s$ at all lengths.
\end{inputclaim}

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
Pairs & $b$ & $u$ & $v$ & $y_*$ & $\delta(y_*)$ & $\exp(F(y_*))/R$\\
\midrule
156142 & 4.431  & 5.0668  & 3.2034  & .068132 & .463095 & .998042\\
38     & 4.452  & 4.9151  & 3.2756  & .076399 & .457533 & .998338\\
16     & 4.479  & 4.7379  & 3.3702  & .087788 & .450132 & .998511\\
45     & 4.552  & 4.3391  & 3.5728  & .120571 & .430647 & .999141\\
9      & 4.6696 & 3.86797 & 3.82626 & .180229 & .400543 & .999996\\
\bottomrule
\end{tabular}
\caption{Opposite pairs of slopes and upper bounds for the optimization.}
\label{tab:slope}
\end{table}

For $n\ge l\ge1$ put
\[
 S(n,l;C,x)=\frac{1}{5^l}
 \sum_{\substack{1\le h\le5^l\\5\nmid h}}\;
 \sum_{W\in U_n}\Phi_n(x+Ch/W).
\]
Here $C$ is a unit at the required precision and $x$ is real.
To append $j\le i$ digits to $P\in U_i$, use
\begin{equation}\label{eq:affine}
 \frac{Ch}{P+10^iV}\equiv\frac{Ch}{P}
              -10^i\frac{Ch}{P^2}V\pmod{5^{i+j}} .
\end{equation}
In \eqref{eq:split} the upper argument therefore has slope
$-Ch/P^2$ in $V$ and a fixed shift on each branch. Summing the
last block first costs at most $B_j(-Ch/P^2)$. For $j\le l\le i$
successive blocks use reductions of the same slope modulo $5^l$.

\paragraph{Completing the initial interval.}
Let $n=l+k$, $0\le k\le l$, $Q=5^n$, $K=5^k$. Insert a nonnegative
weight $g(-Ch/W^2)$ depending only on the slope modulo $5^l$ into
$S$, obtaining $S_g$. Majorize the $h$-interval as in
Proposition~\ref{prop:transfer} using
\[
 w(h)=\mathcal K_K\big((h-(5^l+1)/2)/Q\big)
     =\sum_{|m|<K}c_m e(mh/Q),\quad c_0=1,\quad |c_m|\le1.
\]
Here $\mathcal K_K$ denotes the Fej\'er kernel of order $K$, so $w\ge4K/\pi^2$
on the interval. Extend to all units $h\bmod Q$ and substitute
$\theta=-Ch/W^2$. Writing $\Pi_l$ for conditional expectation
given $\theta\bmod5^l$ and using $5^lK=Q$ gives
\begin{align}
 S_g(n,l;C,x)&\ll
  \EE_\theta\,g(\theta)\big(A_n(\theta;x)+\Pi_l T(\theta)\big),
       \label{eq:complete}\\
 T(\theta)&=\sum_{0<|m|<K} c_m\sum_{W\in U_n}
        \Phi_n(x-\theta W)e\left(-\frac{mC^{-1}\theta W^2}{Q}\right).
       \label{eq:twist}
\end{align}
The expectation is uniform on $\units{n}$ and $T=0$ for $k=0$.

\begin{inputclaim}[projected quadratic sum]\label{inp:proj}
For each class in Proposition~\ref{inp:slope}, $l\ge8$ and $0<k\le l$,
the sum \eqref{eq:twist} satisfies
\begin{equation}\label{eq:projection}
  \norm{\ind_{\cl}\Pi_l T}_2
   \ll (1+l)^{O(1)} c_*^{\,l-k}(a_*L_*)^k,
  \qquad c_*=3.27045,\quad L_*=4.7163 .
\end{equation}
The estimate is uniform in $C,x,\tau$.
\end{inputclaim}

Propositions~\ref{inp:slope} and~\ref{inp:proj} are proved in
Sections~\ref{sec:moments} and~\ref{sec:projection}, respectively.

\subsection{From the two estimates to the exponent}

\begin{proof}[Proof of Proposition~\ref{prop:individual}]
Fix $p=3.82255$ and $R=r^{2p}/5$. First we show that
\begin{equation}\label{eq:balanced}
      \sup_{C,x} S(\floor{pl},l;C,x)\ll R^l.
\end{equation}
Take $l\ge8$, absorbing smaller lengths in the constant.
Partition each class by the integer
$m_0=\floor{\max_{1\le s\le l}v\log^+(B_s(\theta)/D^s)}$ and put
$y=m_0/l$, where $\log^+u=\max(0,\log u)$. There are $O(1+l)$
parts by the uniform bound. By Markov and a union bound each part
$\Omega$ has probability $O((1+l)e^{-yl})$. On it, simultaneously for
$0\le s\le l$, including short lengths by adjusting constants,
\begin{equation}\label{eq:simultaneous}
 B_s(\theta)\ll b^s\min(1,e^{yl/v-sd}),\qquad d=\log(b/D).
\end{equation}
Write $\zeta=1-1/u$ and $\epsilon=\log(b/a_*)$. Within the class set
\[
 \alpha=\frac{\log(a_*/c_*)}{\log(L_*/c_*)},\quad
 \kappa=\frac{\zeta-1/2}{\log(L_*/c_*)},\qquad
 \delta(y)=\max(0,\alpha-\kappa y).
\]
At a fixed part $\Omega$ take $k=\floor{\delta(y)l}$. Decompose the
word into lengths $l+k,l,l,s$, with $s=\floor{pl}-3l-k$. We have
$0\le\delta(y)\le\alpha<0.55<p-3<1$, so $0\le s\le l$.
The first block fixes the slope modulo $5^l$. By \eqref{eq:affine}
the three remaining blocks cost at most $B_l^2B_s$, so use
$g=\ind_\Omega B_l^2B_s$ in \eqref{eq:complete}. Ignoring
polynomial factors in $1+l$, H\"older and Cauchy--Schwarz bound
the integrals over $\Omega$ of $A_{l+k}$ and $|\Pi_l T|$ by
\[
 a_*^{l+k}e^{-\zeta yl},\qquad c_*^{l-k}(a_*L_*)^ke^{-yl/2}.
\]
For $k>0$ the second is at most the first by the choice of $\delta$,
since $k\log(L_*/c_*)\le l\log(a_*/c_*)-(\zeta-1/2)yl$.
For $k=0$ the error vanishes. Use the exponential bound in
\eqref{eq:simultaneous} for $B_l$ and the minimum for $B_s$.
The result is at most a polynomial times $\exp(lF(y))$, where
\begin{align*}
 F(y)={}&p\log b+2(y/v-d)-(1+\delta(y))\epsilon-\zeta y\\
       &+\min\{0,\ y/v-(p-3-\delta(y))d\}.
\end{align*}
Rounding block lengths changes the bound by a constant factor.

The second argument of the minimum starts negative and increases,
since $1/v-\kappa d>0.1877$ in every row of Table~\ref{tab:slope}.
Before its zero the derivative of $F$ on each linear piece is at
least $3/v-\zeta>0.0425$, using $\epsilon>d$. Afterwards it is at
most $2/v-\zeta+\kappa\epsilon<-0.0844$. The maximum occurs at
\[
          y_*=\frac{vd(p-3-\alpha)}{1-vd\kappa},
          \qquad \delta(y_*)=\alpha-\kappa y_*>0.
\]
Direct substitution gives the last three columns of the table.
The largest upper bound for $\exp(F(y_*))/R$ is strictly less
than one, which absorbs the polynomial factors and the number
of parts. This proves \eqref{eq:balanced}.

For $h$ in $\T_J(C)$ let $v_0=v_5(h)$, $l=L-v_0$. Split
$\Phi_t(Ch/W)$ at $v_0$ places. The lower argument is zero modulo
$5^{v_0}$, so the weights are independent of $W,h/5^{v_0}$ and
sum to at most $3^{v_0}$. On each branch the remaining argument is
a fixed shift plus $2^{-v_0}C(h/5^{v_0})/W$ modulo $5^{t-v_0}$.
Each prefix in $U_{t-v_0}$ has $O(r^{v_0})$ extensions by
\eqref{eq:carry}. After normalization this costs at most
$O((3r/5)^{v_0})\sup_{C',x}S(t-v_0,l;C',x)$.

Beyond length $\floor{pl}$ there are $(p-1)v_0+O(1)$ extra digits.
Double the length until a final shorter block suffices. By
\eqref{eq:affine} a block of length $j$ costs $O(b_g^j)$, and
$O(1+\log(1+v_0))$ such factors lose only a polynomial. Hence
\[
 \T_J(C)\ll R^L\sum_{v_0\ge0}(1+v_0)^{O(1)}
        \left(\frac{3r\,b_g^{p-1}}{5R}\right)^{v_0}
       \ll R^L,
\]
since the ratio is below $.528$. As $R^L\asymp r^{2t}/H$, we have
proved $N_{a,m,\eps}(X)\ll X^{E(3.82255)}$ by \eqref{eq:transfer},
uniformly in $\eps$ and $5\nmid am$. Taking $m=1$, $\eps=\boldsymbol0$
gives the proposition since $E(3.82255)<0.504512581$.
\end{proof}

\section{A moment estimate for the slopes}\label{sec:moments}

Three choices of weights control three sums. Ordinary digits give
$A_s$, a six-place majorant handles the supremum in $B_s$, and
five-place Fourier coefficients enter the projection in
Section~\ref{sec:projection}. Appendices~\ref{app:lift}--\ref{app:slopes}
prove the numerical inputs below.

\paragraph{Product weights.}
Fix a block length $m$ and nonnegative summable weights $w(n)$ on
$\Z$. For $s=mJ$ write $\mu_s(n)$ for the total weight of the
representations $n=\sum_{i=0}^{J-1}10^{mi}n_i$, giving each
representation weight $\prod_i w(n_i)$. Put
\[
 G(y)=\sum_n w(n)e(ny),\qquad
 \Psi_s(x)=2^{-s}\sum_{a=0}^{2^s-1}
    \prod_{i=0}^{J-1}\abs{G\left(10^{mi}\frac{x+5^s a}{10^s}\right)} .
\]
The binary character filter gives, for integral $\xi$,
\begin{equation}\label{eq:weightedfilter}
 \abs{\sum_{n\equiv c\bmod 2^s}\mu_s(n)e(\xi n/5^s)}
       \le\Psi_s(2^s\xi).
\end{equation}
Use the following weights.
For $m=1$ take $\ind_{\{0,\ldots,4\}}$, so $\Psi_s=\Phi_s$.
For $m=6$ take $|p_n|$ from the majorant
$P(y)=\sum_{|n|<10^6}p_n e(ny)$ below. For $m=5$ take
$|\gamma_5(n)|$, where $\gamma_s(n)$ is the Fourier coefficient of
$|F_s|$ at $n$. Piecewise smoothness and continuity give
$\gamma_s(n)=O_s((1+|n|)^{-2})$ by integration by parts twice.
Thus products expand absolutely and $|\gamma_s(n)|\le\mu_s(n)$
for $5\mid s$.

\begin{numclaim}\label{num:phi}
For uniform $a\bmod 5^s$ and any real $x$, the norms of $\Phi_s(a+x)$
are $O(d_q^s)$ for the following orders,
\[
\begin{array}{c|ccccc}
 q&1&2&3&7/2&\infty\\ \hline
 d_q&1.582161&\sqrt{2.56365}&1.711272&1.761024&2.500032 .
\end{array}
\]
Write $\ell=d_1$, $\lambda=d_2^2$ and $z=d_\infty$.
Also $\max_{c\bmod10}\sum_{n\equiv c\bmod10}|\gamma_1(n)|\le1.81$.
\end{numclaim}

For constants $(H_0,T_0,q_0,d_0)$ the three bounds we need are
\begin{align}
 \max_c\sum_{n\equiv c\bmod2^s}\mu_s(n)&\ll H_0^s,\notag\\
 \sup_{\theta\in\cl,c,x}
     \sum_{n\equiv c\bmod2^s}\mu_s(n)\Phi_s(x+\theta n)&\ll T_0^s,
       \label{eq:threebounds}\\
 \norm{\Psi_s(a)}_{L^{q_0}(a\bmod 5^s)}&\ll d_0^s.\notag
\end{align}
The middle bound uses a fixed class modulo $5^8$. At lengths
below eight we allow every slope with a bounded loss.

\begin{numclaim}\label{num:weights}
There is a partition of the pairs $\{\theta,-\theta\}$ of units
modulo $5^8$ as in Table~\ref{tab:slope}, and a polynomial $P$
as above satisfying $P\ge |F_6|$, $|p_0|^{1/6}\le1.670547$, for
which \eqref{eq:threebounds} holds with
\[
\begin{array}{c|cccc}
 m&H_0&T_0&q_0&d_0\\ \hline
 1&r&b&7/2&1.761024\\
 6&2.639205&t_*&7/2&1.808928\\
 5&2.9809&5^{1/3}d_3(2.671)^{2/3}&3&1.826952 .
\end{array}
\]
In the order of Table~\ref{tab:slope}, the five values of $t_*$
are $5.316,5.270,5.215,5.114,5.01223$. The last row holds on
the whole unit group. In place of its middle bound it suffices to check
\begin{equation}\label{eq:alias}
 \max_{c\bmod 2^s}
 \sum_{\substack{d\bmod10^s\\d\equiv c\bmod 2^s}}
 \left(\sum_{n\equiv d\bmod10^s}\mu_s(n)\right)^{3/2}\ll 2.671^s .
\end{equation}
\end{numclaim}

Indeed the residues $d$ in \eqref{eq:alias} run once through the
residues modulo $5^s$. H\"older with exponents $3/2,3$ and
Numerical estimate~\ref{num:phi} gives the stated $T_0$.

\paragraph{Fractional shifts.}

For $Q=5^j$ put
\[
 A_j^*(\xi)=\sup_{0\le y\le1}
       \abs{\frac1Q\sum_{a\bmod Q}\Phi_j(a+y)e(-a\xi/Q)}.
\]
An integral displacement of $y$ changes only the phase. We claim
\begin{equation}\label{eq:shiftparseval}
             \sum_{\xi\bmod Q}A_j^*(\xi)^2\ll\lambda^j .
\end{equation}
Indeed $\sup|f|^2\le2\int_0^1(|f|^2+|f'|^2)$ for absolutely
continuous $f$. Apply this in $y$ and sum by Parseval.
Numerical estimate~\ref{num:phi} bounds the undifferentiated term.
After centering, the derivative of the one-digit modulus at scale
$10^{-h-1}$ is bounded almost everywhere by $12\pi\,10^{-h-1}$.
With that factor replaced by one, the lift has $L^2$ norm
$O(\lambda^{h/2}\lambda^{(j-h-1)/2})$. To see this, split after
$h$ and $h+1$ places. Conditional on the low residues each upper
argument is a translate of a uniform residue. Apply Minkowski
to the upper norm, then take the lower norm of the summed weights
$\Phi_h$ (the missing factor averages to one). Sum geometrically
over $0\le h<j$.

\subsection{A contraction with a prescribed translate}

\begin{lemma}\label{lem:contraction}
Assume \eqref{eq:threebounds} with $q_0\ge2$. Fix $0\le e_0<m$.
For an integer $J_0$ and real $x$ put
\[
 Z_s(\theta)=\sum_{\substack{2^s\mid n+J_0\\v_5(n+J_0)=e_0}}
       \mu_s(n)\Phi_s(x+\theta(n+J_0)).
\]
If $p_0\ge2$, $D_0>H_0\ell$ and
\begin{equation}\label{eq:contraction}
 \left(\frac{T_0}{D_0}\right)^{p_0-2+2p_0/q_0}
          \frac{\lambda d_0^2}{D_0^2}<1 ,
\end{equation}
then $\sup_{J_0,x}\norm{\ind_\cl Z_s}_{p_0}\ll D_0^s$ at multiples
of $m$. The supremum is taken after the norm.
\end{lemma}
\begin{proof}
Fix a sufficiently large multiple $k$ of $m$ and work at $s$ large
compared with $k+m$. Let $\mathcal P$ average over the lifts of
$\theta\bmod 5^{s-k-e_0}$. On this fiber the highest $k$ digits
of $\theta(n+J_0)$ are uniform. Split the weights after $s-k$ digits.
Each lower word fixes one upper binary class. By \eqref{eq:split},
the mean bound for $\Phi_k$ and \eqref{eq:threebounds},
\[
                 \mathcal P Z_s\le C(H_0\ell)^k Z_{s-k}.
\]
Here $C$ is independent of $k$ and the class indicator is unchanged.

Write $s=i+j$ with $i,j$ multiples of $m$ and $j\le i\le j+m$.
Put $\theta=\theta_0+5^iu$ and $n=n_0+10^i n_1$. Conditional on
$\theta_0$, the variable $u$ is uniform modulo $5^j$. On each branch
of \eqref{eq:split} the inner sum is
\[
 H(u)=\sum_{n_1\equiv c\bmod 2^j}\mu_j(n_1)
   \Phi_j(y+2^{-i}(n_0+J_0)u+\theta_0 n_1)
\]
with $c,y$ independent of $u,n_1$. The outer weights sum to
$Z_i(\theta_0)$ since $i>e_0$ fixes the valuation on the prefix. The mixed term vanishes because $i\ge j$.

Expand $H$ in the shift variable of $\Phi_j$. Projection retains
the modes with $5^k\mid\xi$ since $v_5(n_0+J_0)=e_0$. Multiplication
by $2^{-i}(n_0+J_0)$ identifies at most $5^{e_0}$ modes. Cauchy
within each group, Parseval and \eqref{eq:weightedfilter} give
\[
 \norm{H-\mathcal PH}_{L^2_u}\le5^{e_0/2}R_j(\theta_0),\qquad
 R_j^2=\sum_{\substack{\xi\bmod5^j\\5^k\nmid\xi}}
              A_j^*(\xi)^2\Psi_j(2^j\theta_0\xi)^2 .
\]
For each residual mode the argument of $\Psi_j$ is uniform among
residues of one valuation below $k$ when $\theta_0$ ranges over all
units. Extending its moment to all residues costs at most $5^k$.
Minkowski in $L^{q_0/2}$ and \eqref{eq:shiftparseval} yield
$\norm{R_j}_{q_0}\ll_k(\sqrt{\lambda}\,d_0)^j$.

Let $M_s=\sup_{J_0,x}\norm{\ind_{\cl}Z_s}_{p_0}$. On the class,
the residual has $L^\infty_u$ bound $O(Z_i T_0^j)$ and $L^2_u$
bound $O_m(Z_i R_j)$. Use the former on $p_0-2$ powers and the
latter on two. Bound $2p_0/q_0$ powers of the lower sum by the
supremum in \eqref{eq:threebounds} and apply H\"older to the remainder.
This gives
\[
 \norm{\ind_\cl(Z_s-\mathcal P Z_s)}_{p_0}^{p_0}
 \ll_k T_0^{(p_0-2)j+2p_0i/q_0}
        (\lambda d_0^2)^j M_i^{p_0(1-2/q_0)}.
\]
Choose $k$ so that $C(H_0\ell/D_0)^k<1/2$. Suppose inductively
$M_i\le C' D_0^i$ at shorter lengths, with $C'\ge1$. Dividing the
last display by $(C'D_0^s)^{p_0}$ bounds the ratio by a constant
depending on $k,m$ times the left side of \eqref{eq:contraction}
raised to $j$, because $i-j$ is bounded. For large $s$ this is less
than $2^{-p_0}$ independently of $C'$. The projection bound handles
the other half. Enlarge $C'$ for the initial lengths.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{inp:slope}]
Use $(p_0,D_0)=(u,a_*)$ for ordinary digits and $(v,D)$ for six
places. Appendix~\ref{app:partition} checks the strict inequalities
of Lemma~\ref{lem:contraction} for every class. In the first case set
$J_0=\tau$, $e_0=0$ and reflect $\theta$ within its class to obtain
the bound for $A_s$. The middle inequality of \eqref{eq:threebounds}
gives $B_s\ll b^s$ for ordinary digits.

For its moment take $6\mid s$ and majorize $|F_s|$ by
$\prod_{i<s/6}P(10^{6i}y)$. The binary average selects $2^s\mid n$.
Sum the resulting phase over $D_s(c)$ and apply
\eqref{eq:weightedfilter} for ordinary digits to get
\[
        B_s(\theta)\le\sum_{2^s\mid n}\mu_s(n)\Phi_s(\theta n),
\]
using six-place weights. Group tuples of indices by the length
$w=0,6,\ldots,s$ of the initial string of zeros. If $w<s$ the first
nonzero index is divisible by $2^6$ but has modulus below $10^6$.
Hence $n=10^w n'$ with $v_5(n')<6$. The initial coefficients cost
at most $1.670547^w$. Splitting at $w$ costs $\Phi_w(0)\ll z^w$ and
leaves $\Phi_{s-w}(x+\theta n')$ with a fixed shift on each branch.
Apply Lemma~\ref{lem:contraction} to the six valuations and include
the all-zero tuple. The norm is
\[
       \ll\sum_{6\mid w,\ 0\le w\le s}
                  (1.670547z)^w D^{s-w}\ll D^s .
\]
For other lengths, the last at most five digits cost a bounded factor
by \eqref{eq:split}.
\end{proof}

For use below, the third row of Numerical estimate~\ref{num:weights}
with $(p_0,D_0)=(4.15,L_*)$ gives \eqref{eq:contraction} with left
side below $0.922$. Consequently
\begin{equation}\label{eq:lowmoment}
 \sup_{J_0,x}\norm{
 \sum_{\substack{2^s\mid n+J_0\\5\nmid n+J_0}}
 |\gamma_s(n)|\,\Phi_s(x+\theta(n+J_0))}_{4.15}
 \ll L_*^s .
\end{equation}
For $5\mid s$ this follows by domination with $\mu_s$. For an
incomplete final block expand the convolution of the two Fourier
series, drop the last binary restriction, and bound the final
lift by $3^4$ and the last coefficient mass by an absolute constant.

\section{The projected quadratic sum}\label{sec:projection}

Distinct lower words can give the same frequency in the high digits
of $\theta$. Grouping them before Parseval makes the \emph{same}
word difference appear in three correlations, giving the saving
in $c_*$.

\subsection{Three correlations}

Take $R$ divisible by five, and put $Q=5^R$. On $\Z/Q\Z$ define
\begin{align*}
 D_c(a)&=\#\{V\in D_R(c):V\equiv a\bmod Q\},\\
 M_{c'}(a)&=\sum_{\substack{n\equiv c'\bmod 2^R\\n\equiv a\bmod Q}}
                         \mu_R(n),\qquad P_x(a)=\Phi_R(x+a),
\end{align*}
where $\mu$ uses the five-place absolute Fourier coefficients.
Write $C_f(d)=\sum_a f(a)f(a+d)$ and $H_x(d)=Q^{-1}C_{P_x^2}(d)$.
The sums are unnormalized except where indicated.

\begin{numclaim}\label{num:corr}
Uniformly in both carries and in $x$,
\[
 \sum_d C_{D_c}(d)^3\ll G_1^R,\qquad
 \sum_d C_{M_{c'}}(d)^3\ll G_2^R,\qquad
 Q^{-1}\sum_d H_x(d)^3\ll G_3^R,
\]
where $(G_1,G_2,G_3)=(20.598,33.896,428.878)$.
\end{numclaim}

Let $A,B,C,E,L,T$ be units modulo $Q$, let $J,z_0$ be arbitrary
residues and $x_0,x_1$ real. Put
\[
 \mathcal L(b,y)=\sum_{V\in D_R(c)}
 M_{c'}(z_0+LV+Tb)\,P_{x_0}(AV+By)\,P_{x_1}(CV+Jb+Ey).
\]
Squaring and fixing $d=V'-V$, apply Cauchy in $y$ between the pair
of $P_{x_0}$ factors and the pair of $P_{x_1}$ factors. Their average
is bounded by $\sqrt{H_{x_0}(Ad)H_{x_1}(Cd)}$, independently of $b$.
The sum over $b$ of the remaining two factors is $C_{M_{c'}}(Ld)$.
Thus H\"older with exponents $3,3,6,6$ gives
\begin{align}
 \sum_b\EE_y\mathcal L(b,y)^2
 &\le\sum_d C_{D_c}(d)C_{M_{c'}}(Ld)
                 \sqrt{H_{x_0}(Ad)H_{x_1}(Cd)}\notag\\
 &\ll(5G_1G_2G_3)^{R/3}.\label{eq:affineblock}
\end{align}
As $(5G_1G_2G_3)^{1/12}<3.270442<c_*$, fix once and for all
a sufficiently large multiple $R$ of five so that the square root
of the left side is at most $c_*^{2R}$.

\subsection{The frequency shared by different prefixes}

In \eqref{eq:twist} let $j=\floor{(l+k)/2}$ and $i=l+k-j$, so
$k\le j\le i\le l$. Write $\theta=\theta_0+5^i u$,
$W=P+10^i V$ with $P\in U_i$ and $V$ in the binary class fixed
by $P$. On each branch in \eqref{eq:split} the upper argument is
$y-\theta_0V-2^{-i}Pu$ with $y$ independent of $u,V$. The lower
weights sum to $F(P)=\Phi_i(x-\theta_0P)$. Put $\beta_m=-mC^{-1}$.
Up to a constant phase the twist is
\[
 e\left((\beta_m P^2 u+2^{i+1}\beta_m\theta_0 P V)/5^j\right)
\]
since $i\ge j$ eliminates the mixed and quadratic terms.

Expand the upper $\Phi_j$ in its integer argument, with frequency
$\xi\bmod5^j$. Put $a_m(P)=2^i\beta_m P$, $\eta=\xi-a_m(P)$.
The combined coefficients of $u,V$ modulo $5^j$ are respectively
\[
              -2^{-i}P\eta,\qquad \theta_0(a_m(P)-\eta).
\]
The projection $\Pi_l$ averages $u$ over lifts modulo $5^{l-i}$,
so it retains precisely $5^k\mid\eta$. The index of the resulting
mode, up to a common unit, is
\[
                b=P\eta/5^k\bmod5^h,\qquad h=j-k .
\]
This is the index to use for Parseval across all prefixes.
Summing over $V$ by \eqref{eq:weightedfilter}, the modulus of the
contribution of each $P,m$ to that coefficient is at most
\begin{equation}\label{eq:threefactors}
 F(P) A_j^*(a_m(P)+5^kb/P)\,G(P,b),\quad
 G(P,b)=\Phi_j\big(2^j\theta_0(a_m(P)-5^kb/P)\big).
\end{equation}
Here $|c_m|\le1$ was used. We bound the sum of these nonnegative
quantities in $\ell^2_b L^2_{\theta_0}$, using counting measure in
$b$ and probability in $\theta_0$.

\subsection{Lifting the affine estimate}

Fix one sign of $m$ and write $w=v_5(m)<k$, $s=k-w$, $e_0=i-j+w$.
We have $i=s+h+e_0$. Fix $P_0\in U_s$ and write
\[
 P=P_0+10^s V,\qquad \theta_0=\theta_*+5^s y,\qquad
 d=a_m(P_0)\bmod 5^k.
\]
Here $V$ denotes the extension of $P_0$ to length $i$.
Given $P_0,d$ the signed $m$ is unique if it exists, since
$0<|m|<5^k$ and $P_0$ is a unit. Define
\[
 F_0=\Phi_s(x-\theta_*P_0),\quad
 G_0=\Phi_k(2^j\theta_*d),\qquad
 U_k^*(d)=\sum_{n_0\equiv 2^j d\bmod10^k}|\gamma_k(n_0)|.
\]
The low data determine $F_0,G_0$ because $v_5(d)=w$. For fixed
$\theta_*$ we claim
\begin{align}
 &\norm{\sum_{\substack{P\in U_i\\P\equiv P_0\bmod10^s}}
     F(P) A_j^*(a_m(P)+5^kb/P)G(P,b)}_{\ell^2_b L^2_y}\notag\\
 &\hspace{35mm}\ll
       (r\sqrt{\lambda})^{e_0} F_0G_0 U_k^*(d)c_*^{2h}.
        \label{eq:prefix}
\end{align}
The variable $y$ is uniform modulo $5^{h+e_0}$.

For \eqref{eq:prefix}, expand $|F_j|$ in its Fourier series.
The binary filter requires $2^j\mid n$, and the discrete
transform requires $n/2^j\equiv\xi\bmod 5^j$. Hence
$A_j^*(\xi)\le\sum_{n\equiv 2^j\xi\bmod 10^j}|\gamma_j(n)|$.
In the convolution $n=n_0+10^kn_1$ this gives
$n_0=2^jd+10^kz_0$ and $n_1\equiv-z_0\bmod2^h$.
Split $F$ at $s$ places and $G$ at $k$. The three lower weights
are independent of $V,b,y$ and sum separately to $F_0,G_0,U_k^*(d)$.
Up to fixed shifts on each branch, the two upper lift arguments
and the residue of $n_1$ modulo $5^h$ are
\begin{align*}
 f(V,y)&=-(\theta_0P-\theta_*P_0)/10^s,\\
 g(V,b,y)&=2^j\big(\theta_0(a_m(P)-5^kb/P)-\theta_*d\big)/10^k,\\
 m'(V,b)&=2^h\big((a_m(P)-d)/5^k+b/P\big)-z_0 .
\end{align*}
We work in the 5-adic arguments, keeping real shifts separately.
All Taylor coefficients are integral there. Indeed $a_m(P)-d$ has
constant term divisible by $5^k$ and $V$-coefficient of valuation
$w+s=k$. In $g$, $5^s y$ multiplies a term of valuation $w$.
Thus $f_V,f_y,g_V,g_y,m'_V,m'_b$ are units, since differentiating
$1/P$ in $V$ adds a factor $10^s$ with $s\ge1$.

Split the $h$ places into blocks of length $R$ and a possible
shorter last block, using base $10^R$ for $V$ and the coefficient
index and base $5^R$ for $b,y$. Dominate the coefficient by successive
convolutions of $\mu_R$ and the true absolute coefficients on the
incomplete block. Keep each signed representative in passing to the
next block.

After $a$ places are fixed, write
$V=V_*+10^a v$, $b=b_*+5^a u$, $y=y_*+5^a t$.
Subtract the fixed low arguments and divide by $10^a$ in the two
lifts and the coefficient congruence. Once $a\ge R$, every term of
degree at least two vanishes modulo $5^R$ because it contained
$5^{2a}$ before division. Up to fixed translations the three
arguments, in order, are
\[
 f_Vv+2^{-a}f_y t,\quad
 g_Vv+2^{-a}(g_bu+g_y t),\quad
 m'_Vv+2^{-a}m'_b u \pmod{5^R}.
\]
All derivatives are evaluated at the fixed digits. These are precisely
the unit multipliers required in \eqref{eq:affineblock}. The low data fix one
binary class each for the word and coefficient. The index congruence
contributes $M_{c'}$ and the two lifts give the $P_{x_i}$ factors.

Induct backwards. After $a$ places the remaining $\ell^2_b L^2_y$
norm, omitting fixed weights, is at most
\[
 C_R(r\sqrt\lambda)^{e_0} c_*^{2(h-a)}
\]
uniformly in fixed digits, representatives and shifts. At $a=h$
only $F$ and the word have $e_0$ places left. There are $O(r^{e_0})$
choices by \eqref{eq:carry}, each costing $O(\lambda^{e_0/2})$ in
$L^2$ since $y$ enters linearly with unit coefficient. At fixed
current $u,t$ apply Minkowski in the higher digits to sum over
words, coefficient indices and branches. The bound for the higher digits multiplies
the sum of the current nonnegative weights. Taking the
$\ell^2_u L^2_t$ norm of this sum costs at most $c_*^{2R}$ by
\eqref{eq:affineblock}. The first and any incomplete block cost
$O_R(1)$ by finite coefficient mass. Monotone convergence justifies
the sums. This proves \eqref{eq:prefix}.

\subsection{Summing the lower digits}

\begin{proof}[Proof of Proposition~\ref{inp:proj}]
At a fixed $w$, use the triangle inequality over the two signs,
$P_0$ and $d$ in \eqref{eq:prefix}. Enlarge the sum over $d$ to
all residues of valuation $w$ modulo $5^k$. The conditional norm
is at most a constant times
\[
   (r\sqrt{\lambda})^{e_0}c_*^{2h} A_s(\theta_*;x)\Sigma_w(\theta_*),
 \qquad
 \Sigma_w(\theta_*)=
 \sum_{v_5(d)=w}U_k^*(d)\Phi_k(2^j\theta_* d).
\]
Since $j\ge k$, the latter sum is exactly
\[
      \sum_{\substack{2^k\mid n\\v_5(n)=w}}
                 |\gamma_k(n)|\Phi_k(\theta_* n).
\]
In the convolution at lengths $w,s$, the first coefficient index
must be $10^w J_0$ for an integer $J_0$. Its total absolute mass
is at most $1.81^w$ by Numerical estimate~\ref{num:phi}. Indeed
each prescribed class modulo $10^w$ fixes one class modulo ten
for the first index and then one class modulo $10^{w-1}$ for
the remaining index, so the one-digit estimate iterates. The first
$w$ lift weights sum to $\Phi_w(0)\ll z^w$. For the remaining
index $n'$ we have $2^s\mid n'+J_0$, $5\nmid n'+J_0$ and the
remaining lift has a fixed shift on each branch. By \eqref{eq:lowmoment},
\[
             \norm{\Sigma_w}_{4.15}\ll(1.81z)^w L_*^s .
\]
In every class $1/u+1/4.15<1/2$. Apply H\"older to the product
with $A_s$ using Proposition~\ref{inp:slope}. For $s<8$ drop the class
indicator and absorb the bounded-length $A_s$ in the constant.
Since $e_0=i-j+w$ and $2h=l-k+O(1)$, summing over $w$ yields
\[
 \norm{\ind_\cl\Pi_l T}_2
 \ll c_*^{l-k}(a_*L_*)^k
    \sum_{w=0}^{k-1}\left(\frac{r\sqrt{\lambda}\,1.81z}{a_*L_*}\right)^w .
\]
The ratio is below $0.971$. This proves \eqref{eq:projection}.
\end{proof}

\subsection{Prescribed parities for an individual step}

\begin{corollary}\label{cor:patterns}
With $p=3.82255$ in \eqref{eq:scales}, we have
\[
        N_{a,m,\eps}(X)\ll X^{0.504513}
        \qquad(5\nmid am)
\]
uniformly in the prescribed parity pattern. In particular, the number
of different patterns on these $2t+1$ places among
$2^1,\ldots,2^{\floor X}$ is $\gg X^{0.495487}$.
\end{corollary}

\begin{proof}
The proof of Proposition~\ref{prop:individual} kept the translation
$\tau$ throughout, so each pattern occurs $O(X^{E(3.82255)})$ times.
Divide $\floor X$ by this upper bound for the second assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixedK}]
Take $a=m=1$, $b=0$. The units digit is even. By the unrounded
bound of Corollary~\ref{cor:patterns},
\[
 S_K(X)\ll X^{E(3.82255)}\sum_{j=0}^{\min(K,2t)}\binom{2t}{j}
 \ll_K X^{E(3.82255)}(\log X)^K\ll_K X^{0.504513},
\]
since $E(3.82255)<0.504512581$. Enlarge the constant for bounded $X$.
\end{proof}

\appendix

\section{Carry count and digit transform}\label{sec:cert}

\paragraph{Convention for the numerical proofs.}
We test inequalities on positive vectors. Iteration only selects a
vector, whose stored entries are then taken as exact. For any
monotone, positively homogeneous map $T$, $TV\le cV$ with $\inf V>0$
gives $T^n1\le c^n V/\inf V$. Unless specified, we round to nearest
with unit roundoffs $2^{-53}$ (binary64) and $2^{-24}$ (binary32)
and form trigonometric tables in 160-bit MPFR before conversion.
The chord error on a cell of width $h$ is at most
$h^2\sup|f''|/8$, also for complex $f$ by projection onto real lines.
One-sided derivatives suffice at the endpoints.

\subsection{The carry count}
Put $M=2^{22}$. For a nonnegative vector indexed by $0\le b<M$ define
\[
 (\mathcal B V)(b)=\max_{\beta\in\{0,1\}}
 \sum_{\substack{0\le d\le4\\d\equiv b\bmod2}}
 V\left(5^{-1}\frac{b+M\beta-d}{2}\bmod M\right).
\]
Indeed, a first digit $d\equiv c\bmod2$ leaves the class
$5^{-1}(c-d)/2\bmod 2^{s-1}$. For $s\ge23$ the next bit $\beta$ of
$c$ is common to all $d$, giving the maximum above when only
$b=c\bmod M$ is retained. For $V_i=\mathcal B^i1$,
\texttt{check\_subsqrt.c} verifies
\begin{equation}\label{eq:carrycert}
           10^6 V_{24}(b)\le 2500001 V_{23}(b)
            \qquad(0\le b<2^{22}).
\end{equation}
All entries are positive and at most $3^{24}$. Bound the counts
at length 22 by a multiple of $V_{23}$ and induct using
\eqref{eq:carrycert} to obtain \eqref{eq:carry}.

\subsection{Bounding the two boundary integrals}

Divide $[0,\pi]$ into $M_\theta=25600$ equal cells, the first
12160 for \eqref{eq:firstarc}. For $z=e^{i\theta}$ the absolute
coefficient sums of $(A,B)$ weighted by $1,j,j^2$ are bounded by
$(.134,.552),(.367,1.547),(1.665,6.968)$, respectively. Hence
$|\partial_\theta^2 g_z|<100$ and
\[
 |\partial_\theta^2 G_z|\le4\big(2(.367^2+1.547^2)
 +1.665(1+2\cdot.134)+6.968(1+2\cdot.552)\big)<100 .
\]
Interpolate before taking moduli. The chord error is below
$130/M_\theta^2$. Including arithmetic, put $\tau=130/M_\theta^2+10^{-9}$.

\paragraph{First arc.}
For angular endpoints $z_0,z_1$ take a linear interpolant $f$ on
$x_i=i/D_0$, $D_0=1600$. Start at one and iterate
$(\mathcal L_{z_0}+\mathcal L_{z_1})f$ at the knots 16 times,
normalizing at zero. Check $.05<f(x_i)<5$ and set $\mu=\max f$,
$d=\max|f'|$. Since $\sum |u_{|d|}|\le5+4(.134+.552)$, spatial
derivatives of $g_z$ of orders one and two are bounded by 250
and 5000. Each $(j+x)/10$ stays on one linear piece over a parent
cell. Applying the chord bound to $g_z f$ there and using linearity
of $\beta f$ on the parent gives the valid rate
\[
 \beta=\max_{\substack{0\le i\le D_0\\b=0,1}}
  \frac{\mathcal L_{z_b} f(x_i)+\mu\tau+
       (5000\mu+500d)/(800D_0^2)+10^{-8}}{f(x_i)}
         +10^{-8}.
\]

\paragraph{Second arc.}
Use $k=20$, $N=2^k$. For each angular cell let $W_-$ and $W_+$ be
the smaller and larger endpoint values of $G_z(0)$, decreased and
increased respectively by $\tau$. The recorded comparisons have
$1<W_-\le W_+<12$. Set $V[0]=1$ and visit $1\le j<N$ in decreasing
order of $v_2(j)$, forming
\[
 V[j]=\frac{\max_{b=0,1}|G_{z_b}(j/N)|+\tau}{W_-}
                      V[10j\bmod N].
\]
For $j$ odd the recurrence uses exactly $k$ factors. The sum $S$
of the entries at odd indices bounds $E_k$ in exact arithmetic.
The cell rate used in the calculation is
\[
   \beta=\sqrt{W_+\big(1+(1+10^{-8})S+10^{-10}\big)/2}+10^{-8}.
\]

\paragraph{Rounding.}
In \texttt{cert\_disc.c} the angles in units of $\pi$ are at most
eight in modulus. Input errors below $10^{-14}$, fewer than 200
binary64 operations per endpoint (contraction disabled) and absolute
sums below 100 fit within the $10^{-9}$ allowance, also for $W$.
Modulus is 1-Lipschitz. Fewer than 100 further operations with
$f<5$ and $f>.05$ are covered by the two $10^{-8}$ guards on
the first arc. On the second, each product uses at most 20 ratios
with denominators above one. The relative summation bound
$nu/(1-nu)$ for $n=2^{19}+100$, $u=2^{-53}$, is below $10^{-8}$.
With upward MPFR rounding for logarithms, mean and exponential,
\texttt{fine.out} gives geometric means at most $1.313771$ and
$1.773413$ on the two arcs and $1.537879$ over all cells directly.

\section{Bounds for the lifted digit product}\label{app:lift}

\subsection{The mean and the maximum}

Put $g(x)=1+2\cos(2\pi x)+2\cos(4\pi x)$, so $|g|=|F_1|$.
For $0\le x\le1$ let $x_j=(j+x)/10$ and $H_j(x)=|g(x_j)|/2$
for $0\le j<10$. The sign of $g(x_j)$ is constant on the open
interval, since its zeros are at the nonzero fifths. In particular
\[
 |H_j|\le 5/2,\qquad |H_j'|\le 3\pi/5,\qquad |H_j''|\le\pi^2/5 .
\]
For $Tf(x)=\frac15\sum_j H_j(x)f(x_j)$, expanding both averages
gives $\EE_a\Phi_s(a+x)=T^s1(x)$. Take
$f(x)=1+.63435w+.0886w^2$, $w=x(1-x)$.
The program \texttt{check\_subsqrt.c} evaluates $Tf/f$ at $i/8192$,
$0\le i\le8192$, with outward rounding. The bounds for $f,f',f''$
in absolute value are $1.17,.68,1.5$. Hence
$|(Tf-cf)''|<9$ for $0\le c\le2$. Taking $c$ to be the maximum
grid ratio and adding $9/(8\cdot8192^2)$, since $f\ge1$, gives
$Tf/f<1.582160718$. Positivity proves the mean estimate.

For the maximum use $T_i(\cos u)=\cos(iu)$ and put
\[
 p(t)=2.150005+2(.822619T_1(t)+.425T_2(t)+.155354T_3(t)+.022027T_7(t)).
\]
On the grid $i/2^{14}$ in $[-1,1]$ the minimum of
$p(t)\pm(4t^2+2t-1)$ over both signs is $5\cdot10^{-6}$ by integer
comparison with denominator $10^6\,2^{98}$. The second derivatives
are bounded by 54 using $4,24,784$ for $T_2,T_3,T_7$. Hence
$p(\cos(2\pi x))\ge|g(x)|$. Its Fourier coefficients $w_j/10^6$
are nonnegative. Substitution in $\Phi_s$ and binary filtering leave
$\sum_i10^ij_i\equiv0\bmod2^s$. Absolute values remove the shift.

Use the carry operator of Appendix~\ref{sec:cert} with $M=2^{25}$,
digits $0,\pm1,\pm2,\pm3,\pm7$ and multipliers $w_j$. Call it $A$.
From $V=10^{10}$ iterate $AV/2500000$ rounded to nearest integers,
ties up. At test 85 before replacement, \texttt{certify\_phi\_zero.c}
finds $AV\le2500032V$ with $0<V<10^{12}$. Row sums fit in 64
unsigned bits. Divide by $10^6$ and induct to get $z=2.500032$.

\subsection{The second moment}\label{app:pair}

Consider $D_s(b,x,y)=\EE_a\Phi_s(a+x)\Phi_s(a+b+y)$ for integral
$b$ and $0\le x,y\le1$. Retain $b$ modulo $Q=5^{12}$. Its next
digit specifies $b+AQ\bmod5Q$ with $0\le b<Q$ and $0\le A<5$.
Condition on $a\bmod5$ in \eqref{eq:split}. For each pair
$0\le k,l<10$, $l\equiv b+k\bmod5$, the contribution is
\[
 \tfrac15 H_k(x)H_l(y)D_{s-1}(b',x_k,y_l),\qquad
 b'\equiv(b+AQ+k-l)/10\pmod Q .
\]
Here and below cancel the power of five before inverting the power
of two. The higher digits of $a$ are uniform in the smaller group.
The same $A$ occurs in the whole sum.

Write $B_i(x)=\binom3i x^i(1-x)^{3-i}$ and choose coefficients
$K_{kui}$ such that
\[
 H_k(x)B_u(x_k)\le\sum_{i=0}^3 K_{kui} B_i(x).
\]
Both functions are nonnegative. Write $b=5a_0+t$, $0\le t<5$,
and put
\[
 R_{t,h;ij,uv}=\tfrac15\max\left(0,\sum_{l=t+k-5h}K_{kui}K_{lvj}\right)
 \quad(-1\le h\le2),
\]
where the sum uses $0\le k,l<10$. With all basis indices running
from 0 to 3, the comparison is
\[
 \max_{0\le A<5}\sum_{h,u,v}R_{t,h;ij,uv}
   V_{2^{-1}(a_0+AQ/5+h)\bmod Q,uv}
       \le 2.56365\,V_{b,ij}.
\]
Indeed each corrected cubic majorizes the nonnegative factor it
replaces. Dropping negative coefficients increases the resulting
bound since $V$ and the basis are nonnegative. Thus
$\sum V_{b,ij}B_i(x)B_j(y)$ controls the recursion, absorbing lengths
through 12 by positivity. Set $b=0$, $x=y$ at the end.

In \texttt{pair.c} try three cubics, interpolating respectively at
$0,1/4,3/4,1$, at the endpoints with value and slope at $1/2$,
and in value and slope at $1731/8192,1-1731/8192$. Use centered
differences of step $1/8192$. Raise all Bernstein coefficients
by the maximum nonnegative deficit on the grid $i/8192$. Select
the least sum of positive parts and add $120/(8\cdot8192^2)+10^{-10}$
to all coefficients. Trial coefficients have modulus at most four,
so second differences bound the cubic's second derivative by 96.
For $H_k(x)B_u(x_k)$ the bound is four using $.3,.12$ for the
derivatives of $B_u(x_k)$. The guard covers fewer than 100 binary64
operations with cosine errors below $10^{-14}$. Adjusted coefficients
have modulus below 12. Add another $10^{-10}$ in $R$ before division
by five for ten products and additions.

Iterate from one with normalization. Reflection $b\mapsto-b$
transposes the basis indices by exchanging $k,l$. At zero use the
larger transposed entry. Each row and lift uses 64 nonnegative
binary32 fused multiply-adds. The guard $1.00001>(1-2^{-24})^{-66}$
covers conversion and division too, with $10^{-10}<V<10^{10}$
making $64\cdot2^{-126}$ negligible. The best guarded ratio through
step 135 is below $2.563645$.

\subsection{Higher moments}\label{app:high}

Let $Q=5^{10}$ and condition on the low residue $a\bmod Q$.
For $t=0,\ldots,4$ and $j\in\{a\bmod5,(a\bmod5)+5\}$ put
\[
 u_j(t)=2^{-1}((a+tQ-j)/5)\bmod Q,\qquad
 W_{a,x}(t)=\sum_j H_j(x)V(u_j(t),x_j).
\]
For a positive function $V$ the sufficient comparison at order $q$ is
\begin{equation}\label{eq:knotmoment}
             \EE_t W_{a,x}(t)^q\le d_q^q V(a,x)^q .
\end{equation}
At length ten the conditional norm is $O(d_q^{10}V(a,x))$ by
positivity. For the induction expose the next digit $t$ and apply
Minkowski in the higher digits to \eqref{eq:split}. Each branch
has uniform remaining residue with low digits $u_j(t)$. Apply
induction, then average the $q$th powers over $t$ using
\eqref{eq:knotmoment}. Finally remove the conditioning.
Use a linear interpolant with $B=60$ equal cells in $x$ for every
$a$. Child knots occur at parent knots. If the two child values
are $y,z'$ on the relevant piece, the child slope in $x$ is
$B(z'-y)/10$. The product rule gives the chord allowance
\[
             \frac{1.98\max(y,z')+.378 B|y-z'|}{8B^2}
\]
for each term of $W$. Add it at both endpoints, taking the larger
allowance at a shared knot. The vector between knots is bounded by the
convex combination of guarded endpoint vectors. Minkowski and linearity
of $V$ reduce \eqref{eq:knotmoment} to the knots.

In \texttt{condition.c} increase each $H_j$ by $10^{-12}$ for the two
cosines and addition. With $10^{-14}<V<10^{14}$, the ratio guard
$1.00000001$ covers 1000 roundings of relative size $2^{-52}$,
including products and a square root for $7/2$. The chord difference
uses two given entries, exact at equality. Iterating from one through
step 54, \texttt{phi\_ten.out} gives guarded minima below
$5.011372<1.711272^3$ and $7.247333<1.761024^{7/2}$.

\subsection{One Fourier coefficient class}

The sign of $g$ gives
\[
 \gamma_1(n)=\ind_{|n|\le2}-4\sum_{d=-2}^2
                      \int_{1/5}^{2/5}\cos(2\pi(n-d)x)\,dx .
\]
For $|n|>2$ the sine numerators sum to zero at each endpoint.
Subtract $1/n$ from $1/(n-d)$ to obtain
$|\gamma_1(n)|\le 8/(|n|(|n|-2))$. Beyond $N=1600$ the two tails
in either parity class sum to at most $8/(N-1)$ by telescoping
in steps of two. This covers any class modulo ten. Evaluating
$0\le n\le N$ and reflecting, \texttt{carry\_wiener.c} gives
a maximum including this tail below $1.795$. The extra $10^{-9}$
covers absolute errors of $10^{-14}$ per coefficient in the finite
sum. This proves Numerical estimate~\ref{num:phi}.

\section{Product weights and their transforms}\label{app:weights}

Set $K=10^m$, $L=2^m$, $Q=5^m$, so $K=LQ$. We prove the mass and
transform bounds in Numerical estimate~\ref{num:weights} for $m=5,6$.

\subsection{A character sum for prescribed binary classes}\label{app:renew}

Let nonnegative summable weights on $\Z^d$ have total mass $W>0$
and normalized Fourier series $Z(\xi)=W^{-1}\sum_n w(n)e(n\cdot\xi)$.
For $J$ successive independent digits with probabilities $w/W$ and
place values $K^i$, let $M_J$ be the largest probability of any
residue modulo $L^J$, multiplied by $L^{dJ}$. For a fixed $k$ put
\[
 \eta_k=\sum_{\substack{\nu\bmod L^k\\\nu\not\equiv0\bmod L}}
             \prod_{i=0}^{k-1}|Z(K^i\nu/L^k)|.
\]
For vectors the restriction excludes those with every coordinate
divisible by $L$. We claim
\begin{equation}\label{eq:renewgeneral}
 M_J\le C_k+\eta_k\sum_{j=0}^{J-k}M_j,\qquad
 M_J\ll_k(1+\eta_k)^J .
\end{equation}
Indeed, expand the binary filter. Every nonzero character has a
unique reduced numerator modulo $L^v$, $1\le v\le J$, nonzero
modulo $L$. Terms with $v<k$ and the constant term cost $O_k(1)$.
For $v\ge k$ fix that numerator modulo $L^k$. The factors at
places $v-k,\ldots,v-1$ are fixed. In the first $v-k$ places
sum the remaining numerator digits before taking absolute values.
Orthogonality selects the required residue modulo $L^{v-k}$, with
factor $L^{d(v-k)}$. The remaining phase has modulus one, so this
costs at most $M_{v-k}$. Multiplication by $Q^{v-k}$ permutes the
allowed numerators for the last $k$ factors. This proves the first
inequality, and induction gives the second by a geometric sum.
Thus the unnormalized mass in one class is
$O_k((W(1+\eta_k)/L^d)^J)$.

\subsection{The six-place polynomial}\label{app:poly}

For $m=6$, take $p_0,\ldots,p_{K-1}$ exactly as the nearest
binary64 values in \texttt{m6\_mean.poly}, and $p_{-j}=p_j$.
Put $U=\prod_{j<m}g(10^jx)$, $W=\sum_n|p_n|$.
For $S=P\pm U$, a grid of spacing $h$ and
$\Delta_i=S_{i-1}-2S_i+S_{i+1}$, the lower bound on cell $i$ is
\[
 \min(S_i,S_{i+1})-\tfrac18\max(0,\Delta_i,\Delta_{i+1})
       -\tfrac5{192} h^4\|S^{(4)}\|_\infty.
\]
Taylor expansion bounds the error of $\Delta_i$ as an approximation
to $h^2S''(ih)$ by $h^4\|S^{(4)}\|_\infty/12$. Interpolating the
second derivative adds $1/8$ in place of $1/12$. Divide the sum
of these constants by eight in the one-sided chord estimate.
We use $\|S^{(4)}\|_\infty\le(6.284K)^4(W+Q+1)$.

In \texttt{abs\_moment.c}, using \texttt{certify\_sparse.c}, the
first two terms together exceed $.00466608$ at $h=2^{-27}$,
and the curvature and arithmetic allowances are below $.00466168$
and $.00000373$, respectively. Thus $P\ge|U|=|F_6|$. The same
calculation gives
\[
 p_0<21.734535<1.670547^6,\quad W<21627.573,\quad
 \eta_4<.000020027
\]
for weights $|p_n|$, using a transform of length $2^{24}$ for
$\eta_4$. By \eqref{eq:renewgeneral},
$21627.573(1+.000020027)/64<2.639205^6$.

The two even polynomials occupy separate real and imaginary channels
without frequency overlap. With $u=2^{-53}$, twiddles formed from
two tabulated factors have error below $16u$. A radix-two butterfly
then costs at most $64u$ times the sum of input moduli. Iteration
gives output error at most $((1+64u)^{28}-1)(W+Q)$.
The allowance $10^{-10}(W+Q+1)$ covers both signs, second differences
and summing $W$ with at least 64 bits of precision. For $\eta_4$ add
$10^{-10}$ to normalized moduli, capping at one by positivity.
Guard the sum by $1.000001$ and add $10^{-12}$ for at most
$2^{24}+4$ successive roundings.

\subsection{The five-place coefficients}\label{app:spline}

Take $m=5$, $f=|F_5|$, $a_n=|\gamma_5(n)|$, and
$B_r=\sum_{n\equiv r\bmod K}a_n$. For \eqref{eq:alias} use a
second sequence $w_n=a_n\sqrt{B_{n\bmod K}}$. For each target
modulo $K^J$, the first index lies in a fixed class modulo $K$.
Over this class apply
\[
 \Big(\sum a_n x_n\Big)^{3/2}
 \le\Big(\sum a_n\Big)^{1/2}\sum a_n x_n^{3/2}.
\]
Each actual $n$ determines the remaining target by subtraction and
division by $K$. Iteration and summation over targets in one binary
class bound \eqref{eq:alias} by the mass of that class for $w_n$.

We explain how to enclose both infinite sequences. Put
$N=5^5\,2^{18}=819200000$. Every zero of the centered product $U$
lies on the grid $K^{-1}\Z$, contained in $N^{-1}\Z$.
Write $f^\circ$ for the periodic linear interpolant of $f$ on
the finer grid, $E=f-f^\circ$, and $S_4=\sum d^4$ over the $5^5$
centered frequencies $d=\sum_{i<5}10^i d_i$, $|d_i|\le2$.
On the open cells the squared integral of $E''$ sums to
$(2\pi)^4 S_4$ by Parseval. Since $E$ vanishes at cell endpoints
and $E'$ has mean zero on each cell, the two interval Poincar\'e
inequalities give
\[
 \|E'\|_2\le(2\pi)^2\sqrt{S_4}/(\pi N),\qquad
 \|E\|_2\le(2\pi)^2\sqrt{S_4}/(\pi N)^2.
\]
Continuity makes the cellwise first derivative the weak derivative.
Cauchy with weights $1+(n/N)^2$ gives
\[
 \sum_n|\widehat E(n)|
 \le\sqrt{1+\pi N}\left(\|E\|_2^2+
       \frac{\|E'\|_2^2}{(2\pi N)^2}\right)^{1/2}
 \le 8\sqrt{S_4/N}/N .
\]

Let $D_u=N^{-1}\sum_{0\le j<N}f(j/N)e(uj/N)$, real and even.
Integrating the triangular basis gives
$\widehat{f^\circ}(n)=D_{n\bmod N}\big(\sin(\pi n/N)/(\pi n/N)\big)^2$,
interpreted as $D_0$ at zero. On each residue modulo $N$ the squared
quotients sum to one by evaluating the interpolant of a grid character
at zero. Thus $|\widehat{f^\circ}(n)|$ are the coefficients of the
linear interpolant of $\sum_{u<N}|D_u|e(ju/N)$. For any divisor of $N$,
including $K$ and $256K$, class masses are sums of $|D_u|$.
For $w_n$ multiply by the approximate $\sqrt{B_r}$ before the last transform.

If $e_1$ bounds the $\ell^1$ error in $a_n$ and $B_*$ is the
largest approximate $B_r$, the error in $w_n$ is at most
$1.5\sqrt{B_*+e_1}\,e_1$. Indeed the derivative of
$x\mapsto x\sqrt{\sum x_i}$ on each class has absolute column sums
$\frac32\sqrt{\sum x_i}$. Integrate along the line segment, using
continuity at zero and truncation.

\paragraph{Numerical bounds.}
With $u=2^{-53}$, the transforms in \texttt{spline.c} have 18 binary and five
radix-five stages. Scale ideal stages to be unitary. Each input path
uses at most two complex multiplications and four additions with
twiddle errors below $10u$, costing at most $80u$ times the input
modulus before scaling. Cauchy gives relative Euclidean error at most
$80\sqrt5 u$ per stage and below $10^{-12}$ overall with normalization.
The path bound also gives absolute output error below $10^{-12}$
times the unscaled input mass. Underflow contributes below $10^{-200}$.

The first input has norm $\sqrt Q$, and taking absolute real parts
is nonexpanding. After the second transform Cauchy bounds the
$\ell^1$ error by $3\cdot10^{-12}\sqrt{NQ}<.000005$. Residue sums
have at most 8192 positive terms, hence relative error below
$2\cdot10^{-12}$. Recorded masses are below 8000 and 5000, $B_*<12$.
Including the interpolation and last transform, the allowances are
\[
 e_1=8.1\sqrt{S_4/N}/N+.00002<.00515,\qquad
 e_3=1.6\sqrt{B_*+e_1}\,e_1+.00005 .
\]
In \eqref{eq:renewgeneral} use the interpolation of the absolute grid
values plus the allowance in the numerator, and the zero value
minus the allowance in the denominator. The sum uses a factor
$1.000001$ for at most $2^{25}$ terms. In \texttt{spline5.log}
the upper bounds for $(W,\eta_5)$ are $(7531.565,.000001)$ and
$(4339.732,.001026)$, respectively. Their values of $W(1+\eta_5)/32$
are below $2.9809^5$ and $2.671^5$. This proves both mass bounds.

\subsection{The lifted transforms for five and six places}

Use $B=400$ for $m=5$ and $B=64$ for $m=6$. For $0\le i<K$,
$0\le b<B$, let $U_{i,b}$ bound $|G((i+x)/K)|$ on
$b/B\le x<(b+1)/B$. For five places take the largest absolute
grid value between the outward-rounded endpoints, plus $e_1$.
For six use a grid of size $2^{28}$ and the two-sided version of
the chord bound in Appendix~\ref{app:poly} for $G$.

For residues $i\bmod Q$ the comparison is
\[
 \frac1Q\sum_{d=0}^{Q-1}
 \left(\frac1L\sum_{j=0}^{L-1}U_{i+Qj,b}
  V_{L^{-1}(d-j)\bmod Q,\,\floor{B(i+Qj)/K}}\right)^{q_0}
                       \le T V_{i,b}^{q_0}.
\]
Condition on the first block $i$ and expose the next block $d$.
Splitting $\Psi$ as in \eqref{eq:split} at a block boundary gives a
uniform child with first block $L^{-1}(d-j)$ and shift
$(i+Qj+x)/K$, whose bin is fixed since $B\mid K$. As in
\eqref{eq:knotmoment}, Minkowski before averaging over $d$ gives
the rate $T^{1/(mq_0)}$.

From one, normalized iterations in \texttt{spline.c} (16 steps)
and \texttt{abs\_moment.c} (10 steps) give $T<8431.491<1.826952^{15}$
and $T<254591<1.808928^{21}$ respectively. Guards $1.0000001$ and
$1.000001$ cover positive sums of at most 64 terms followed by at
most 15625 powers, using a square root for the half power.

\section{Pointwise bounds on the slope classes}\label{app:slopes}

It remains to prove the middle bound of \eqref{eq:threebounds}
for $m=1,6$. Write $\Lambda=4\theta$. Splitting
$\Phi_s(x+\theta(n_0+10^j n_1))$ at $j$ places leaves coefficient
$\theta$ on $n_1$. Thus comparison vectors may depend on the slope
class. We retain signed integer representatives.

\subsection{Two ordinary digits at a time}

Take $R=2^r$, $Q=5^q$, $r\ge4$, $q\ge2$ in this subsection.
For required binary class $c$ and real shift $x_0+\delta$,
$x_0\in\Z$, $0\le\delta\le1$, retain
\[
 b=c\bmod R,\qquad c_0=b\bmod4,\qquad a=x_0+\theta c_0\bmod Q .
\]
The next data are $c\equiv b+R\beta\bmod4R$ and
$x_0+\theta c_0\equiv a+QA\bmod25Q$. Write $w=i+10j=c_0+4u$
for the two bottom digits, $0\le i,j\le4$. For each such $w$ and
$0\le v<4$, form
\begin{align*}
 b'&=25^{-1}((b+R\beta-w)/4)\bmod R,\\
 h&=a+QA+\Lambda u,\qquad \xi=h\bmod25,\quad k=\xi+25v,\\
 4a'&\equiv(h-\xi)/25-v+\Lambda(b'\bmod4)\pmod Q,\qquad
 y=(k+\delta)/100 .
\end{align*}
These formulas follow by subtracting $w$ in the binary condition
and applying \eqref{eq:split} to the lift. The sufficient comparison
at rate $B$ is
\begin{equation}\label{eq:twoordinary}
 \max_{\substack{0\le\beta<4\\0\le A<25}}
   \sum_{w,v}\tfrac14|F_2(y)|V(b',a',y)\le B^2 V(b,a,\delta).
\end{equation}
Both high digits are common to the sum. Induct in steps of two
using the positive interpolant $V$, absorbing lengths below
$\max(r+2,q+2)$. This covers the tested class $\Lambda\bmod25Q$.

\paragraph{Interpolation check.}
Use 15 equal cells and hats $L_j(y)=\max(0,1-|15y-j|)$.
Each hat is affine on every parent cell since $15\delta=100j-15k$
at a child knot. Put $H=|F_2(y)|/4$. The centered frequencies
$n=i+10l$, $-2\le i,l\le2$, satisfy $\sum n^2=5050$ and
$\sum |n|=306$. The sign of the centered product is constant on
$0<\delta<1$. Hence
\[
 |H'|\le 306(2\pi)/400<4.81,\qquad
 |H''|\le 5050(2\pi)^2/40000<5,\qquad |(HL_j)''|<8 ,
\]
where the last estimate uses $|L_j'|\le.15$ in the parent variable.

Let $e_N$ be the maximum positive excess (or zero) of $HL_j$
over its chord at $N+1$ equally spaced samples on a cell.
At both endpoints \texttt{check\_last\_cone.c} adds
$e_{16}+1/(2\cdot240^2)+10^{-10}$, taking the larger correction at
shared knots. For all 3000 active triples of $k$, cell and hat,
\texttt{check\_kernel.c} verifies
\[
 e_{16}+\frac1{2\cdot240^2}-e_{128}-\frac1{1920^2}>7.6\cdot10^{-6}.
\]
This covers the finer chord error $8/(8\cdot1920^2)$ and errors
below $10^{-11}$ in each excess (cosine errors below $10^{-14}$).
Round increased coefficients upwards to binary32. It suffices to
test 16 knots. For each $\beta,A$ at most three hats meet the
child interval, giving at most $9\cdot4\cdot3$ nonnegative fused
multiply-adds per component. Use $1.000020>(1-2^{-24})^{-108}$
before the square root and normalized iterates from one, checking
$10^{-12}<V<10^{12}$.

\subsection{Six-place coefficient weights}\label{app:wslope}

Take $K=10^6$, $Q=15625$, $L=64$, $P_0=5^q$ for $q=0,1,2$,
and $N=QP_0$. Write the required carry modulo $L^2$ as $c+L\beta$
with $0\le c,\beta<L$. Write the shift as $x_0+\delta$ with
$x_0$ integral and $|\delta|\le1/2$. Let
\[
 X=x_0+\theta c\bmod N,\qquad a=X\bmod P_0,\qquad
 d=L\theta=16\Lambda\bmod N .
\]
For $0\le k<Q$ put $i=c+Lk$ and $h=Q^{-1}(\beta-k)\bmod L$.
The two possible coefficient indices are $i-\epsilon K$,
$\epsilon=0,1$, omitting $-K$. Their weights are $|p_{i-\epsilon K}|$
and their new carries are $c'=(h+\epsilon)\bmod L$.

Write $X+dk\equiv a_0+Qz\bmod N$ with $0\le a_0<Q$, $0\le z<P_0$.
For branch $0\le v<L$ put
\[
 y=(a_0+Qv+\delta)/K,\quad \sigma=\ind_{v\ge32},\quad
 \delta'=y-\sigma,\quad
 a'\equiv L^{-1}(z-v)+\sigma+\theta(c'-\epsilon)\pmod {P_0}.
\]
Indeed the alternative index $i-K$ changes the integer shift
after splitting by $-\theta$, and recentering adds $\sigma$.
Allow $|\delta|\le129/256$ in these states to include all children.
The sufficient comparison at a fixed slope is
\begin{equation}\label{eq:finiteweight}
 \max_{\beta,\,X\equiv a\bmod P_0}
 \sum_{k,\epsilon}|p_{i-\epsilon K}|
       \sum_{v=0}^{L-1}\frac{|F_6(y)|}{L}V(c',a',\delta')
        \le t_*^6 V(c,a,\delta).
\end{equation}
For $P_0=1$ omit the residue coordinate. Induction as above handles
all lengths. Negating the word and shift sends
$(c,a,\delta)$ to $(-c\bmod L,-a+d\ind_{c\ne0}\bmod P_0,-\delta)$.
Impose this symmetry on $V$ and check nonnegative parent shifts.
Opposite slopes have the same supremum by evenness of $\Phi_s$.

\paragraph{Continuous shifts.}
For $q=0$, $V$ depends only on $c$ and shifts can be recentered in
$[-1/2,1/2]$. Otherwise divide $[0,1/2]$ into $D=4$ or 8 equal bins,
extending the last to $129/256$, and reflect. For nonnegative
parents $0\le a_0+\delta<Q$, so $v$ determines the child bin.
Test each closed bin separately and use either bound at a shared endpoint.
For each fixed $a_0,v$, the centered product in $|F_6(y)|$ has
constant sign on an open unit interval of $\delta$ and its
frequencies in that variable have modulus below $2/9$. Its second
derivative has modulus at most $5^6(4\pi/9)^2<31000$.
On a mesh $1/256$ add
\[
             \big(31000/(8\cdot256^2)+10^{-6}\big)/L
\]
to each branch factor before multiplication by the child value.
Cosine errors below $10^{-14}$ in $4\cos^2+2\cos-1$ and six
factors of modulus at most five give product error below $10^{-8}$.
The $10^{-6}$ also covers summation of 64 terms. For $q>0$ maximize
over mesh points in each bin separately for each $k,\epsilon$.
For $q=0$ group points $j/256$, $0\le j\le128$, by $\floor{10j/129}$.
Within a group maximize guarded $\Phi_6$ for each $a_0$, then
maximize the whole sum over groups. Even across groups a chord
is bounded by the larger guarded endpoint sum.

\subsection{Evaluation}
For $q=0$ pair the combined weight of the two indices at $k$
(including $V(h),V(h+1\bmod L)$) with the guarded value at
$X+dk\bmod Q$. To bound all lifts of $(d,X)$ modulo $A=625,3125$,
group $k$ modulo $A$. Each group maps bijectively to the prescribed
class. Sorting both lists in decreasing order bounds their scalar
product. Refine failures, using the actual permutation at $A=Q$.
For 625 binary32 terms including conversion the rounding factor is
below $(1-2^{-24})^{-626}<1.00004$. Other direct sums use binary64.
The final factor is $1.0001$.

In \texttt{weighted\_all.c} three iterations at $A=625$ select a
common even vector, sufficient for 6205 of the 6250 opposite pairs
modulo $Q$. Use six separate iterations for each remaining pair.
The maximum guarded sixth power is below $22566.62<5.31592^6$
in \texttt{exact.out}. For refinements \texttt{weighted\_zero.c}
uses eight iterations from one per slope.

For $q=1,2$ use \texttt{weighted\_one.c} or \texttt{weighted\_fine.c},
with slopes and iteration counts in \texttt{reproduce.sh}. Only
full-mesh comparisons count. Normalize state maxima by the first
entry and enforce reflection. For each fixed $c$ and bin evaluate
\eqref{eq:finiteweight} by two convolutions. Place weights at
$(k\bmod L,N-1-(dk\bmod N))$ and child sums at
$(\beta-k\bmod L,X+dk\bmod N)$. Repeat the child array once in
the second coordinate. Read the convolution at $(\beta,X+N-1)$.
Padding to the next power of two at least $2N$ prevents wraparound
there, giving lengths $2^{18},2^{20}$ ($2^{15}$ in one dimension for $q=0$).

\paragraph{Error in the convolutions.}
For Euclidean input norms $A_2,B_2$ combining both channels, output
error is at most $10^{-12}A_2B_2$. Scale forward stages to be unitary
for analysis. Each radix-two or radix-four path uses one complex
product and at most two complex additions. Distributing the real
rounding factors over products and sums with twiddle error $2u$ gives
path error at most $32u$ times input modulus before scaling, $u=2^{-53}$.
Cauchy gives relative norm error $64u$ per stage. Splitting a packed
transform by conjugation and half sums and differences is isometric
on both channels with error below $8u$.
Over at most 26 stages each forward relative error is below
$2\cdot10^{-13}$. Cauchy bounds the absolute sum error of frequency
products by $4.1\cdot10^{-13}A_2B_2$ including multiplication and
addition. After cancelling the scaling, inverse paths have amplitude
one and error below $(1+32u)^{26}-1$. Packing two inverse rows by
an intermediate complex addition costs at most twice this plus $8u$.
This gives the claimed allowance including normalization, with
underflow below $10^{-200}$ in absolute value.

The file check \texttt{check\_input.c} gives
$\max_c\sum_{n\equiv c\bmod64}|p_n|^2<902$. For $q>0$ we have
$A_2<31$ since the placement is injective, and
$B_2\le730\sqrt{4LN}\max V$ since $\Phi_6\le3^6$.
For \texttt{weighted\_one.c}, $.01<V<100$, so the error after
division by the parent entry is below $1.02$. For the packed runs
the recorded extrema satisfy $.08<V<1.01$, giving error below
$.003$ even for $q=2$. For $q=0$ the corresponding bounds are
$A_2<31\sqrt2\max V$, $B_2\le730\sqrt{2Q}$ and $.05<V<20$,
giving error below $.003$. The comparison multiplies the largest
ratio by $1.0001$ ($1.0005$ at $q=2$) and adds $.001$ in these
convolutions. All the maxima used exceed 14000 before taking
sixth roots, so these allowances suffice.

\subsection{The partition and the final comparisons}\label{app:partition}

Represent each pair by $0<\Lambda<5^8$, $5\nmid\Lambda$,
$\Lambda\bmod625\le312$. Starting with the 250 pairs modulo 625,
test \eqref{eq:twoordinary} at $q=2,3,4,5$ with $r=5,6,6,7$
respectively and up to 14 iterations from one. Split failures
into five lifts. At threshold $4.430$ there remain $41,47,45,49$
unresolved classes. A separate sweep at $4.66999$ leaves
$12,8,6,2,1$ through $q=6$, with accepted bounds below $4.669591$.
For the five lifts of the last residue $103192\bmod5^8$ use $q=7$,
$r=6,6,6,9,7$ in increasing order. The bounds are below
$4.642,4.629,4.656,4.666,4.641$, giving $4.6696$ everywhere.

The following rule defines the partition. Start at
$(x,y)=(4.430,5.31592)$. For pairs unresolved at $4.430$ use the
$q=5$ bound for $x$, improved by any $q=6$ test ($r=7$, 220 entries
in \texttt{refinements.txt}). Minimize $y$ over the available refinements
indexed by $\pm16\Lambda\bmod5^6$ for $q=0$ and by
$\Lambda\bmod5^{6+q}$ for $q=1,2$. Assign the pair to the first
row with
\[
  \min(4.6696,x+10^{-6})\le b,\qquad y+10^{-6}\le t_* .
\]
Weighted sixth powers are checked again after raising the unprinted
root by $10^{-8}$, within the allowance for seven-place printing.
The program \texttt{verify\_cover.c} checks all 156250 pairs and
gives the following upper endpoints.
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
Pairs & Ordinary & Six places\\
\midrule
156142&4.430001&5.315921\\
38&4.451081&5.269750\\
16&4.478618&5.214930\\
45&4.551605&5.113276\\
9&4.669600&5.012223\\
\bottomrule
\end{tabular}
\end{center}
The output \texttt{verify\_cover.out} lists all 108 representatives
outside the first row. This proves Numerical estimate~\ref{num:weights}.

Finally \texttt{check\_five.c} substitutes the rounded inputs
using outward intervals. The largest left sides of
\eqref{eq:contraction} for ordinary and six-place weights are below
$.999999014$ and $.999999393$. The corresponding mass tests use
$r\ell<a_*$, $2.639205\ell<D$ and $1.670547z<D$. The largest
$\exp(F(y_*))/R$ is below $.999995371$, the valuation ratio in
Section~\ref{sec:slopes} is below $.527041$ and
$.50451258008<E(3.82255)<.50451258009$.

\section{Proof of the three correlation bounds}\label{app:corr}

\subsection{Three representations of a digit difference}

In $D_R(c)$ equal differences modulo $5^R$ agree modulo $10^R$
by the binary condition, hence as integers since their range has
length below $10^R$. Their digits in $[-4,4]$ are unique by reduction
modulo ten. Thus $\sum_d C_{D_c}(d)^3$ counts strings of $R$ vectors from
\[
 \mathcal S=\{(\delta,t_1,t_2,t_3):|\delta|\le4,\
                  0\le t_i,t_i-\delta\le4\},\qquad
 |\mathcal S|=5^3+2\sum_{j=1}^4 j^3=325 ,
\]
with integer coordinates and weighted sum in the class
$(0,c,c,c)\bmod2^R$ for place values $10^i$. Apply
\eqref{eq:renewgeneral} in dimension four with $m=1$, $k=11$ and unit
weights on $\mathcal S$. The finite sum is
$\eta_{11}<.01403165$, giving
$(325/16)(1+.01403165)<20.598$.

For \texttt{digit\_cert.c} set $N=2^{11}$, write the numerator as
$(u,x_1,x_2,x_3)$ and put $Y=2u+\sum_i x_i\bmod 2N$. Centering the
intervals at $2+\delta/2$, the modulus of $325Z$ at place $h=10^a$
equals that of
\[
 \sum_{j=0}^4(2-\ind_{j=0})\cos(\pi jhY/N)
       \prod_{i=1}^3 \sum_{\ell=j-4,j-2,\ldots,4-j}
                                \cos(\pi\ell h x_i/N).
\]
Permute the $x_i$ and change their signs while keeping $Y$ fixed
by changing $u$ to $u+x_i$ for a reflection. This preserves
primitivity. Use sorted $0\le x_i\le N/2$ with the permutation
multiplicity and two signs per interior coordinate. For $Y$ take
both signs except at $0,N$, respecting the parity of $\sum_i x_i$.
If all $x_i$ are even require $(Y-\sum_i x_i)/2$ odd.
The multiplicities sum to $2^{44}-2^{40}$.
The error per cosine is below $10^{-15}$. Each sum of at most
five cosines has error below $10^{-14}$, and a product of three
has error below $10^{-12}$. The addition of $10^{-10}$ before
division by 325 covers these errors and the sum over $j$. For
the positive products and nested sums the guard $1.000001$
covers fewer than 20000 serial roundings on any path.

\subsection{Mixed correlations}

On a finite cyclic group and for nonnegative real functions write
$C_{f,g}(d)=\sum_z f(z)g(z+d)$ and put
\[
 \mathcal R(f)=\left(\sum_d C_f(d)^3\right)^{1/6},\qquad
 \mathcal V(f)=
 \left(\EE_d(\EE_z f(z)^2 f(z+d)^2)^3\right)^{1/12}.
\]
For arbitrary translations $a_i$ we have
\begin{equation}\label{eq:mixed}
 \sum_d\prod_{i=1}^3 C_{f_i,g_i}(d+a_i)
      \le\prod_{i=1}^3\mathcal R(f_i)\mathcal R(g_i).
\end{equation}
H\"older reduces this to bounding $\sum_d C_{f,g}(d)^3$.
With unnormalized Fourier transforms on a group of size $n$ this
last sum is
\[
 n^{-2}\sum_{\xi+\eta+\zeta=0}
 \overline{\widehat f(\xi)\widehat f(\eta)\widehat f(\zeta)}
             \widehat g(\xi)\widehat g(\eta)\widehat g(\zeta).
\]
Cauchy gives $\mathcal R(f)^3\mathcal R(g)^3$, as required.

In the average over $d,z_1,z_2,z_3$ of
$\prod_{i=1}^3 f(z_i)^2 f(z_i+d)^2$, replace each of the twelve
copies of $f$ by its own nonnegative function, with its own
translation. This average is at most the product of the twelve
$\mathcal V$ values. Indeed split the two functions at each
position between two groups, apply Cauchy, then use
\eqref{eq:mixed} on their squares with probability measures.
By expansion, both functionals satisfy the triangle inequality
on nonnegative functions. Also $\mathcal R(f)\le\sum_z f(z)$,
by summing $C_f$ before cubing.

\subsection{The coefficient masses}

Put $K=10^5$, $L=32$, $Q=3125$, $T=256$, $a_n=|\gamma_5(n)|$.
For a positive vector $v$ on residues modulo $T$ and
$c\bmod LT$ define on $\Z/Q\Z$
\[
 w_c(z)=\sum_{\substack{n\equiv c\bmod L\\n\equiv z\bmod Q}}
              a_n v((c-n)/K\bmod T).
\]
Division cancels $L$ then inverts $Q$. The finite comparison is
\begin{equation}\label{eq:mucompare}
 \mathcal R(w_c)\le 18.841799\,v(c\bmod T)\qquad(c\bmod LT).
\end{equation}
Apply \eqref{eq:mixed} to six masses $M$ with independent carries
and arbitrary translations of the three differences. We claim its
left side is $\ll G_2^R$ times the six corresponding $v$ factors.
Start at $T\le2^R<LT$, $5\mid R$. Fix the low block of the common
difference and of each starting point, choosing six actual coefficient
indices $n$ in the required classes. Subtracting these indices and
dividing by $K$ changes higher arguments by the same unit $L^{-1}$
and fixed translations. New binary classes are $(c-n)/K$.
Apply induction and sum the lower indices. This leaves six $w_c$
in \eqref{eq:mixed}, bounded using \eqref{eq:mucompare}.
Since $18.841799^6<33.896^5$, the claim follows.

For $c=b+Lh$, $0\le b<L$, enumerate $n=b+Li+Kj$, $0\le i<Q$.
The vector index is $Q^{-1}(h-i)-j\bmod T$. Using $i$ instead
of $n\bmod Q$ preserves $\mathcal R$ by an affine permutation.
The residue sums modulo $KT$ from Appendix~\ref{app:spline} have
total absolute error below $.00515$. Thus the error in
$\mathcal R(w_c)$ is at most $.00515\max v$ by the triangle
inequality, monotonicity and the bound by the sum of entries.
The program \texttt{mu\_corr.c} starts at one, adds this error
to each proposed upper sixth root and takes maxima by class
modulo $T$ for the next normalized vector. It checks
$.01<v<100$ and raises each proposed root to the sixth power
with margin $10^{-8}$ before adding the error. The final factor
$1.000001$ covers fewer than 50000 positive operations along a
path. At $T=256$, iteration 10, the ratio is below $18.8417984$.

\subsection{The lifted digit correlation}

Use the notation of Appendix~\ref{app:high}. Here $V$ is a new
positive interpolant on the same grid, and the comparison is
\begin{equation}\label{eq:phi12}
       \mathcal V(W_{a,x})^{12}\le G_3 V(a,x)^{12},
\end{equation}
where $\mathcal V$ acts on $\Z/5\Z$. On $\Z/5^R\Z$ expand
$\mathcal V^{12}$ with twelve copies of $\Phi_R$, each
with its own integer translate and fractional shift $x_\nu$.
Condition on the low ten digits of $d,z_1,z_2,z_3$, giving low
residues $a_\nu\bmod5^{10}$. The conditional average is
$\ll G_3^R\prod_{\nu=1}^{12}V(a_\nu,x_\nu)$. Indeed at $R=10$
use positivity. Expose one more digit of each variable. The twelve
new digits $t_\nu$ are the same four-variable forms modulo five
with translations from carries. For each input choose a lift $j$
in \eqref{eq:split}. The higher variables acquire a common unit
$2^{-1}$ and translations, with new low residues $u_j(t_\nu)$.
Induction and summing lift weights leave the product of the twelve
$W_{a_\nu,x_\nu}(t_\nu)$. Average by the twelve-function inequality
and \eqref{eq:phi12}. Remove the conditioning and set all shifts
equal for the third bound.

For $w=W_{a,x}$ at a knot put $C_j=\sum_t w(t)^2 w(t+j)^2$
modulo five. The numerator in \eqref{eq:phi12} is
$(C_0^3+2C_1^3+2C_2^3)/625$. The triangle inequality for
$\mathcal V$ permits the same knot test and chord allowances as in
Appendix~\ref{app:high}. The extra positive polynomial has degree
twelve and fewer than 1000 successive roundings even counting
repeated factors. With the same range check and guard $1.00000001$,
\texttt{phi\_corr.c} gives a ratio below $428.877775$ through
step 54. This finishes the proof of Numerical estimate~\ref{num:corr}.

\section{Scope of the Lean proof}\label{app:lean}

In \texttt{DecimalPowers}, \texttt{most\_steps} proves
Corollary~\ref{cor:secondmoment} without numerical hypotheses.
The declaration \texttt{individual} deduces Theorem~\ref{thm:fixedK}
from \texttt{NumericalInputs}. The computations and their extension
to all lengths in Appendices~\ref{app:lift}--\ref{app:corr} are
outside Lean. We record the correspondence.

\paragraph{Ordinary digits.}
Use Appendix~\ref{app:lift} at orders $1,2,7/2,\infty$ and
$|\gamma_1|$ with mass at most $1.795$ per decimal class. Pull the
classes of Appendix~\ref{app:partition} back by $\theta\mapsto4\theta$.
Assign nonunits arbitrarily since only units are tested, and absorb
short lengths in a common constant.

\paragraph{Block weights.}
The binary mass and lifted norm bases $H,d$ may be taken as follows.
\[
\begin{array}{c|cc}
 m & H^m & d^{mq_0}\\ \hline
 5 & 7531.565(1+.000001)/32 & 8431.491\\
 6 & 21627.573(1+.000020027)/64 & 254591
\end{array}
\]
For $5\mid s$ enumerate the integers with coefficients $\gamma_s(n)$
and majorant $\mu_s(n)$. Absolute convergence allows reflection for
the Fourier sign and multiplication of block transforms, giving
$\Psi_s$ with the uniform shift bound of Appendix~\ref{app:weights}.
Group by decimal residue and apply H\"older to \eqref{eq:alias}
at base $2.671$ and the unnormalized third moment
$O((5\cdot5.011372)^s)$.

For $s=6J$ retain each tuple of indices in $\prod_{i<J}P(10^{6i}y)$
with coefficient $\prod_i p_{n_i}$ and weight $\prod_i|p_{n_i}|$.
Frequencies divisible by $10^s$ require every $n_i=0$ by successive
reduction modulo $10^6$ since $|n_i|<10^6$. The deleted mass is
$|p_0|^J\le1.670547^s$. Use the last column of the table in
Appendix~\ref{app:partition} for the affine bounds.

\paragraph{Correlations.}
Indexing mass by $n-c$ translates it without changing its
autocorrelation. In Numerical estimate~\ref{num:corr}, multiplying
the last average by $Q^4$ converts it to the unnormalized sum of
cubes for the squared lift.

\paragraph{Code and data.}
The C programs, coefficient table, numerical output and Lean proofs are available at
\url{https://github.com/bogdan27182/finiteness_power_of_two}.

\paragraph{Use of generative AI.}
We used generative AI systems to develop and review the arguments,
write the programs for the numerical estimates and draft the manuscript.
The author directed the search and takes responsibility for the manuscript.

\bigskip
\noindent
\textsc{Bogdan Dumitru}\\
Faculty of Mathematics and Computer Science, University of Bucharest, Romania\\
\emph{Email address:} \href{mailto:bogdan.dumitru@fmi.unibuc.ro}{\texttt{bogdan.dumitru@fmi.unibuc.ro}}


\begin{thebibliography}{9}

\bibitem{v2}
B.~Dumitru, \emph{Counting powers of two with few odd decimal digits},
Hexagon preprint, \href{https://hexagonmath.org/2612.03265v2}{hexagon:2612.03265v2}
(2026).

\bibitem{oeis}
OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer Sequences},
\href{https://oeis.org/A068994}{A068994}, Powers of 2 with all even digits.

\end{thebibliography}
\end{document}